\documentclass[11pt,letterpaper]{article}
\usepackage[letterpaper,margin=1in,headheight=15pt,headsep=16pt,footskip=31pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,graphicx,microtype,fancyhdr,xcolor}
\usepackage{hyperref}
\definecolor{ink}{HTML}{17354A}
\definecolor{teal}{HTML}{006D67}
\definecolor{rust}{HTML}{A64220}
\definecolor{muted}{HTML}{415D6A}
\hypersetup{colorlinks=true,linkcolor=teal,urlcolor=teal,citecolor=teal,
pdftitle={A statistical phase transition in split Langevin molecular dynamics},
pdfauthor={Michael J Reale and ChatGPT Astra}}
\renewcommand{\arraystretch}{1.16}
\newtheoremstyle{result}{7pt}{5pt}{\normalfont}{}{\bfseries\color{teal}}{.}{.5em}{}
\theoremstyle{result}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\R}{\mathbb R}
\newcommand{\Prob}{\mathbb P}
\newcommand{\E}{\mathbb E}

\newcommand{\Var}{\operatorname{Var}}
\newcommand{\doi}[2]{\href{https://doi.org/#1}{#2}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\topic}[1]{\textbf{\color{teal}#1}\enspace}
\begin{document}
\pdfbookmark[1]{Abstract}{opening}
{\sffamily\small\bfseries\color{rust} MOLECULAR DYNAMICS \quad / \quad INVERSE PROBLEMS}\par
\vspace{6pt}
{\fontsize{25}{28}\selectfont\bfseries\color{ink}A statistical phase transition in split\\
Langevin molecular dynamics\par}
\vspace{4pt}
{\large\color{muted}What one position record reveals about its initial velocity\par}
\vspace{8pt}
{\large Michael J Reale, Ph.D.\textsuperscript{1} \quad and \quad ChatGPT Astra}\par
{\small\color{muted}\textsuperscript{1}Graviterra \qquad 22 December 2026 \qquad Revised preprint (v2)}\par
\medskip
\topic{Abstract.}
How much can a position record reveal about the launch velocity?
For the BAOAB integrator, one infinite record of exact post-launch positions recovers the position at the first thermostat and hence the initial velocity if the initial position is known.
At fixed step and bath, any fixed split before the midpoint makes all launch laws equivalent. We characterize this transition for nonuniform splits with coupled Borel forces and give the exact finite testing risk.

Independent Gaussian displacements of relative amplitude $\epsilon$ in the dynamics prevent perfect recovery. For known initial position, the infinite-record Fisher information $J(\epsilon)$ grows as $\epsilon^{-1}$ at midpoint timing. When the revealed log drift ratios satisfy a Brownian invariance principle, $\log J(\epsilon)/\log(1/\epsilon)$ converges in law to a uniform variable on $[0,2]$. Halving the noise on the same schedule gives a ratio $J(\epsilon/2)/J(\epsilon)$ whose limiting law puts equal mass on one and four. The rescaled log-information curve converges in law to the Brownian maximum at first attainment of a prescribed range. The limiting slope switches at Poisson times in log range.

For a free particle with known starting position, one BAOAB position strictly dominates the entire exact phase trajectory from the same positive lag onward. For a common boost of an interacting molecule the comparison requires only invariance along the boost direction, independent baths at common friction and temperature, and the solution assumptions of Corollary~\ref{cor:boost}. When both free launch coordinates are unknown, the infinite BAOAB record and delayed exact future are incomparable. We also study rotations, non-Gaussian kicks and recording precision.

\medskip
{\color{teal}\hrule}
\smallskip
\topic{A practical consequence.}
Two ways of saving a trajectory can lead to different answers even if the difference in storage is one frame. At a sufficiently small step for a globally Lipschitz acceleration, omitting a single BAOAB position makes the remaining infinite laws equivalent. Every pair of distinct velocities at a fixed starting position had singular laws before that omission.

\smallskip
{\small\color{muted}Keywords\quad Langevin splitting, identifiability, Gaussian shifts, trajectory storage.}

\medskip
{\small
\begin{tabular*}{\linewidth}{@{}l@{\extracolsep{\fill}}lr@{}}
\toprule
\textbf{Where to start} & \textbf{Result} & \textbf{Page}\\
\midrule
Which launch coordinates are recoverable? & Theorem~\ref{thm:exact} & \pageref{thm:exact}\\
What does a second noise source cost? & Theorem~\ref{thm:rec} & \pageref{thm:rec}\\
Can one simulated frame outweigh an exact future? & Theorem~\ref{thm:advantage} & \pageref{thm:advantage}\\
What happens on the same random schedule? & Theorem~\ref{thm:jointscales} & \pageref{thm:jointscales}\\
What does halving the noise buy? & Theorem~\ref{thm:response} & \pageref{thm:response}\\
How much precision must be saved? & Corollary~\ref{cor:extrema} & \pageref{cor:extrema}\\
How do timing, kicks and rounding interact? & Theorem~\ref{thm:joint} & \pageref{thm:joint}\\
\bottomrule
\end{tabular*}}
\clearpage
\section{The experiment}
\label{sec:experiment}
A simulation saves the position after every step. It discards the launch frame, the velocities and the random numbers. We know the integrator, its parameters and the force. Which functions of the initial state could one read without error from an indefinitely long record?

A free particle illustrates the puzzle. Let $b>0$ be a half step and $v_{n+1}=\alpha v_n+\sigma\xi_n$ with $0<\alpha<1$ and independent standard Gaussian $\xi_n$. Then $q_{n+1}-q_n=b(v_n+v_{n+1})$. If $q_0$ is known, any guess for $v_0$ gives a compatible sequence of velocities. An error $d$ in the guess produces errors $-d,d,-d,\ldots$ in the reconstruction. The discrepancy in reconstructed kicks alternates forever. Averaging with the same signs detects it with vanishing error. If the drifts have lengths $a,b$ instead, the multiplier is $-a/b$. Whether that discrepancy is square summable decides the experiment.

BAOAB splits the evolution into a force kick, a drift, a thermostat, a drift and a force kick \cite{LM}. Eliminating velocities and obtaining two consecutive noise terms is familiar \cite{GJ}. Indeed the free displacements $d_n=(q_{n+1}-q_n)/b$ satisfy
\[
 d_n-\alpha d_{n-1}=\sigma(\xi_n+r\xi_{n-1}),\qquad r=a/b,\quad n\ge1 .
\]
A unit moving-average root and the initial innovation have a substantial statistical literature \cite{DS}. Here the unknown is a fixed launch, with the filter known. Our question runs forward from a boundary value. We also hold the force fixed, unlike path reweighting across potentials \cite{KGK}. The shift criterion itself is classical \cite{Kak,Shepp}. Our contribution lies in the reduction of the launch experiment, its sensitivity to timing, and the quantitative laws when the ideal observation or update changes.

\subsection{A schedule and its measured coordinate}
Take $q_n,v_n\in\R^d$, $d<\infty$, in unwrapped Cartesian coordinates. Let $f_n,g_n$ be known finite Borel velocity increments, and $D_n,\Sigma_n$ diagonal with entries $\alpha_{i,n}\ge0$, $\sigma_{i,n}>0$. Fix positive drift lengths $a_n,b_n$. One step with independent standard Gaussian vectors $\xi_n$ is
\begin{equation}\label{eq:scheme}
\begin{aligned}
 w_n&=v_n+f_n(q_n), & t_{n+1}&=D_n w_n+\Sigma_n\xi_n,\\
 q_{n+1}&=q_n+a_n w_n+b_n t_{n+1},&
 v_{n+1}&=t_{n+1}+g_n(q_{n+1}).
\end{aligned}
\end{equation}
BAOAB has $a_n=b_n=h/2$, $f_n=g_n=hF/2$ for acceleration $F$. A scalar friction $\gamma>0$ gives $\alpha=e^{-\gamma h}$ and $\sigma_i^2=(1-\alpha^2)k_BT/m_i$ in consistent units. Arbitrary splits in this paper are mathematical modifications. We assume neither equilibrium nor long-time accuracy.

Put $\theta=q_0+a_0 w_0$, the position just before the first thermostat. For $n\ge1$ set
\begin{equation}\label{eq:exposure}
 r_n=\frac{a_n}{b_n},\qquad
 c_{i,n}=\frac{r_n+\alpha_{i,n}}{b_0\sigma_{i,n}}\prod_{k=1}^{n-1} r_k,
 \qquad I=\left\{i:\sum_{n\ge1} c_{i,n}^2=\infty\right\}.
\end{equation}
The empty product is one. The first split enters $\theta$ and $b_0$. The product starts at step one because the initial position is absent. Write $\Pi$ for projection onto the coordinates in $I$.

\begin{theorem}[Information in one exact record]\label{thm:exact}
Two fixed launches have equivalent record laws precisely when their $\Pi\theta$ agree. Otherwise the laws are mutually singular. A Borel decoder recovers $\Pi\theta$ for every launch on one common event of bath probability one. A Borel function of the launch with values in a standard Borel space is recoverable almost surely for every launch precisely when it is constant on the fibres of $\Pi\theta$.

For any two initial distributions independent of the bath, absolute continuity in either direction and mutual singularity of their record laws are exactly those of their $\Pi\theta$ distributions.
\end{theorem}

\begin{proof}
Use the reference launch $q_0=w_0=0$. Given a position record, solve successively for the reference $t_{n+1}$ using the position equation, and then for the reference innovation $\widehat\xi_n$ using the thermostat equation. Forward simulation is the Borel inverse, for every prefix as well as the infinite record.

The true minus reference velocity gap after matching $q_1$ is $-\theta/b_0$. At matched positions both kick fields cancel, even if they couple all the coordinates. To keep the next positions equal the gap must be multiplied by $-r_n$. Substitution gives the independent observations
\begin{equation}\label{eq:read}
 \widehat\xi_0=\xi_0+\underbrace{\Sigma_0^{-1}(D_0w_0+\theta/b_0)}_{m},
 \qquad (-1)^n\widehat\xi_{i,n}=c_{i,n}\theta_i+(-1)^n\xi_{i,n},\quad n\ge1 .
\end{equation}
The first draw contributes only a finite shift. The affinity of two unit-variance normals separated by $s$ is $\exp(-s^2/8)$. The product criterion \cite{Kak} gives the dichotomy.

For $i\in I$ multiply the later observations by $c_{i,n}$, sum and divide by the corresponding sum of squares. At deterministic horizons where the denominator first exceeds $k^2$, the variance is at most $k^{-2}$. Chebyshev and Borel--Cantelli give a limit $\theta_i$. The centered errors depend only on the bath. Intersect these finitely many events, and define the decoder to be zero on failure of convergence. Equivalence forces every exactly recoverable answer to agree within each fibre. Conversely a Borel representative of a fibre with visible value $y$ sets the other positions to zero, uses $q_{0,I}=y$ and sets $v_0=-f_0(q_0)$.

Conditional on any launch, replace its law by that of this representative. This preserves null events by integration for each initial distribution. The resulting mixtures use a common kernel given $y$, with $y$ still readable almost surely. Integrating sections transfers domination, and pulling back separating sets transfers singularity from $y$. Conversely, a separating event in records gives a kernel probability equal to one for almost every $y$ of the first distribution and zero for almost every $y$ of the second. Reading $y$ transfers domination back as well.
\end{proof}

\subsection{Rates and the meaning of the boundary}
Equivalence means agreement about impossible events. Equivalent laws may be easy to distinguish at small positive error. For two launches and $N$ saved positions put
\begin{equation}\label{eq:risk}
 \Delta_N^2=\|\Delta m\|^2+\sum_i(\Delta\theta_i)^2\sum_{n=1}^{N-1}c_{i,n}^2 .
\end{equation}
The equal-prior Bayes and minimax errors are both $\Phi(-\Delta_N/2)$, with $\Phi$ the standard normal cdf. Project \eqref{eq:read} onto the difference of means and threshold at their midpoint. The two conditional errors agree. Guess at random if $\Delta_N=0$. The full-record Bayes risk is the limit by martingale convergence of the class probabilities. Reflecting the innovations about the midpoint of the mean sequences exchanges the laws. Averaging a Bayes rule with its reflected reverse thus attains equal errors. Every finite prefix has positive density by sequential conditioning.

Suppose the gains $(r_n+\alpha_{i,n})/\sigma_{i,n}$ stay bounded above and away from zero. The following table gives orders of the tail sum in \eqref{eq:risk}, with $N$ large.
\begin{center}
\begin{tabular}{lll}
\toprule
Ratio for $n\ge1$ & Information order & Recovery of $\theta_i$\\
\midrule
$r_n=r<1$ & bounded & no\\
$r_n=1$ & $N$ & yes\\
$r_n=r>1$ & $r^{2N}$ & yes\\
$r_n=(n/(n+1))^p$ & $N^{1-2p}$ if $p<1/2$ & yes\\
 & $\log N$ if $p=1/2$ & yes\\
 & bounded if $p>1/2$ & no\\
\bottomrule
\end{tabular}
\end{center}
The last product telescopes to $n^{-p}$. A schedule approaching the midpoint from below can lie on either side of the transition. When $q_0$ is known, $\theta$ determines $v_0$. Otherwise even the full midpoint leaves a continuum of launches. In contrast, if $D_0$ is invertible, the \emph{joint distribution} of just the first two positions identifies any independent launch distribution. Equation~\eqref{eq:read} gives a Gaussian convolution of an invertible linear image of $(w_0,\theta)$. Divide characteristic functions by the nowhere-zero Gaussian factor and recover $q_0=\theta-a_0w_0$. This is an injectivity assertion with no numerical stability guarantee.

\section{An independent displacement changes the experiment}
\label{sec:bridge}

Consider one coordinate with known $q_0$ and constant $\sigma>0$, $0<\alpha<1$. Add an independent displacement to the \emph{dynamics} at every step, before computing the final kick. Thus
\[
 t_{n+1}=\alpha w_n+\sigma\xi_n,\qquad
 q_{n+1}=q_n+a_nw_n+b_nt_{n+1}+b_n\sigma\epsilon\eta_n ,
\]
where $\xi_n,\eta_n$ are independent standard normals. We still read the resulting positions exactly. This construction includes a particular exact free diffusion transition below. A sensor error added only to a stored position is treated separately in Appendix~A.

Write $r_n=a_n/b_n$ now starting at $n=0$. Let $J_N$ be the Fisher information about $v_0/\sigma$ from $N$ positions, conditional on the full revealed schedule. The reduction uses $b_n$ separately, even though only $r_n$ enters the recursion. A difference $d$ in this normalized velocity gives optimal error $\Phi(-|d|\sqrt{J_N}/2)$. The reduction and formula hold coordinatewise in several dimensions with independent baths, even with coupled force fields.

\begin{theorem}[Backward recursion]\label{thm:rec}
Put $e=\epsilon^2$. For a chronological list of ratios define $J(\varnothing)=0$ and
\begin{equation}\label{eq:riccati}
 J(r,\text{tail})=T_r(J(\text{tail})),\qquad
 T_r(x)=\frac{(r+\alpha)^2+(r^2+e\alpha^2)x}{1+e+ex}.
\end{equation}
Then $J_N=J(r_0,\ldots,r_{N-1})$. The nondecreasing limit $J_\infty$ is finite for every $\epsilon>0$, regardless of subsequent timing.
\end{theorem}
\begin{proof}
First remove the forces. Define $k_0=f_0(q_0)$ and $k_{n+1}=\alpha k_n+g_n(q_{n+1})+f_{n+1}(q_{n+1})$. The free velocity $u_n=w_n-k_n$ evolves by $u_{n+1}=\alpha u_n+\sigma\xi_n$ with $u_0=v_0$. The adjusted displacement
\[
 (q_{n+1}-q_n)/b_n-(r_n+\alpha)k_n
   = r_nu_n+u_{n+1}+\sigma\epsilon\eta_n
\]
is a triangular Borel change with Borel inverse. Each new position can be recovered before $k_{n+1}$ is needed. The resulting Gaussian experiment has covariance independent of the launch and full row rank, since the $\xi_n$ enter with a triangular nonsingular coefficient.

For a noise matrix $M$ of full row rank and mean gap $m$, the squared whitened distance is $\min_{Mz=m}\|z\|^2=m^\top(MM^\top)^{-1}m$ by the least-norm solution. With current normalized velocity gap $d$ and next gap $y$, matching observations costs
\[
 (y-\alpha d)^2+(y+rd)^2/e +xy^2
\]
including a remaining information coefficient $x$. The minimizer is $(e\alpha-r)d/(1+e+ex)$ and substitution gives $T_r(x)d^2$. At $e=0$ the second term imposes $y=-rd$, giving the same recursion. Information cannot decrease with length. It can plateau, for instance if $r_0=e\alpha$, since then $T_{r_0}$ is constant. Choosing $y=0$ on the first step bounds $J_N$ by $\alpha^2+r_0^2/e$ for $e>0$.
\end{proof}

At positive $\epsilon$ the first complete phase state already has a strictly positive density by the two independent noises. Conditioning on this state and appending the common Markov future gives equivalent infinite record laws. A finite information ceiling thus has a direct interpretation as a positive minimum error for each fixed pair.

\topic{A single perturbation at an arbitrary step.}
In fact the displacement variances $e_i\ge0$ can vary without a common lower bound. In the scalar model a single measurable decoder recovers every normalized launch almost surely under its own law exactly when
\[
 e_i=0\quad\text{for all }i,\qquad
 \sum_{i\ge0}(r_i+\alpha)^2\prod_{j<i}r_j^2=\infty.
\]
One positive displacement variance at any finite index prevents perfect recovery, however small it is and even if every other variance vanishes.

To see this, if $e_k>0$, bound the remaining information starting at step $k$ by $\alpha^2+r_k^2/e_k$. Propagate that finite bound back through the preceding nondecreasing maps in \eqref{eq:riccati}. If all $e_i=0$, the same recursion gives the displayed partial sums exactly. When information diverges, select prefixes with information at least $4^k$. On these prefixes the score at zero divided by information estimates the normalized launch with variance at most $4^{-k}$ and zero bias. Its almost sure limit gives one decoder by Chebyshev and Borel--Cantelli.

\label{page:bounded}Conversely write $P_d$ for the full record law at normalized launch $d$. If $J_n\le B$ for all $n$, the finite likelihood of $d$ relative to $u$ has second moment $\exp((d-u)^2J_n)$ under $P_u$. Thus for any prefix event $A$,
\[
 P_d(A)^2\le \exp((d-u)^2B)\,P_u(A).
\]
This inequality passes to all measurable events by the monotone class theorem. All launch laws are then equivalent. A single decoder for distinct launches would give disjoint sets of full measure for equivalent laws.

\subsection{The constant split and its critical window}
For constant $r$ write
\[
 A=1+e,\quad B=r^2+e\alpha^2,\quad g=(r+\alpha)^2,\quad
 D=A-B,\quad \Delta=\sqrt{D^2+4eg}.
\]
If $\Delta>0$, let $\lambda_\pm=(A+B\pm\Delta)/2$ and $z_N=(\lambda_-/\lambda_+)^N$. For $N\ge1$,
\begin{equation}\label{eq:closed}
 J_N=\frac{2g(1-z_N)}{(D+\Delta)+(\Delta-D)z_N}.
\end{equation}
Indeed the matrix $\left(\begin{smallmatrix}B&g\\e&A\end{smallmatrix}\right)$ acts by $T_r$. Its determinant is $(r-e\alpha)^2$. The ratio of the top and bottom entries in the last column of its $N$th power gives \eqref{eq:closed} by the two eigenvalues. At $\Delta=0$ one has $r=1$, $e=0$ and $J_N=Ng$.

For $\epsilon>0$ take $N\to\infty$ first. The positive fixed point gives the three small-noise regimes
\begin{equation}\label{eq:phases}
 J_\infty=\frac{2g}{D+\Delta}\ \sim\
 \begin{cases}
     g/(1-r^2) & r<1,\\
     (1+\alpha)/\epsilon & r=1,\\
     (r^2-1)/\epsilon^2 & r>1 .
 \end{cases}
\end{equation}
There is also a joint finite-length limit. For $N(r-1)\to u$ and $N(1+\alpha)\epsilon\to z\ge0$, set $w=\sqrt{u^2+z^2}$. Then
\begin{equation}\label{eq:window}
 \frac{J_N}{N(1+\alpha)^2}\longrightarrow
   \frac{1}{w\coth w-u},\qquad 0\coth 0:=1 .
\end{equation}
Indeed $ND\to-2u$, $N\Delta\to2w$ and $z_N\to e^{-2w}$, where the exponential uses Euler's number. At $w=0$, $1-z_N\sim N\Delta$ along nondegenerate terms by $\lambda_+\to1$ and $N\Delta\to0$. This also gives the specified continuous value. At the midpoint the effective crossover length is of order $1/((1+\alpha)\epsilon)$.

\subsection{What a positive sampling delay does}
For $dQ=V\,dt,\ dV=-V\,dt+dW$, take a fixed lag $t>0$, $\alpha=\exp(-t)$,
\[
 \sigma^2=(1-\alpha^2)/2,\qquad c=(1-\alpha)/(1+\alpha),\qquad b_* = t-2c .
\]
The exact transition is
\[
 V'=\alpha V+\sigma\xi,\qquad Q'=Q+c(V+V')+\sqrt{b_*}\,\eta .
\]
Indeed the two stochastic integral kernels at time $s$ before the endpoint are $\exp(-s)$ and $1-\exp(-s)$. Regressing the second on the first gives coefficient $c$ and residual variance $b_*>0$ since $\tanh(t/2)<t/2$. Setting $a=b=c$ and $\epsilon=\sqrt{b_*}/(c\sigma)$ in the preceding result gives the physical velocity information
\[
 J_\infty/\sigma^2=\sqrt{t/(t-2\tanh(t/2))}-1 .
\]
It is finite for every fixed lag. Omitting the independent residual alone would give unbounded information.

More generally, for a globally defined kinetic Langevin diffusion on Euclidean phase space with smooth position force, scalar friction and nondegenerate isotropic velocity noise, the positive transition density result of Lelièvre, Ramil and Reygner \cite[Remark 2.21]{LRR} applies. At any first positive sampling time the complete phase laws are equivalent. Extending by the common Markov future preserves equivalence by integration, and so does projecting to positions. This argument concerns delayed observation. Observations accumulating at time zero recover the starting position and its right derivative.

\subsection{One BAOAB position can outweigh a complete future}
\label{sec:advantage}

For the normalized free particle, compare a numerical step of duration $t$ to the exact process after the same delay. An experiment dominates another if one can simulate the latter's observation from the former's by a randomization independent of the unknown parameters. Such a simulation transfers every decision rule. This is the comparison of experiments of Blackwell \cite{Blackwell}.

\begin{theorem}[The role of the missing initial position]\label{thm:advantage}
Let $t>0$ and use the preceding $\alpha,\sigma,c,b_*$. In the numerical experiment use a thermostat with that same $\alpha,\sigma$ and no independent displacement.
\begin{enumerate}
\item If $q_0$ is known, a \emph{single} BAOAB position at time $t$ strictly dominates the complete exact phase trajectory from time $t$ onward for inference about $v_0$.
\item If both $q_0,v_0$ are unknown, the infinite BAOAB position record and that exact future are incomparable.
\item More generally let the first numerical drifts be $a,b>0$ with $a+b=t$. The numerical record dominates the exact future for unknown $(q_0,v_0)$ if and only if $a=c$ and the tail series in \eqref{eq:exposure} diverges. In that case domination is strict. A midpoint tail at fixed bath and step suffices. A zero limiting average of the log ratios alone does not suffice. For instance $r_n=n/(n+1)$ gives squared products $(n+1)^{-2}$ and finite exposure with bounded gains.
\end{enumerate}
\end{theorem}
\begin{proof}
By the Markov property the exact future is equivalent as an experiment to the first phase state. It gives independent observations
\[
 V'=\alpha v_0+\sigma\xi,\qquad Q'-cV'=q_0+c v_0+\sqrt{b_*}\,\eta.
\]
At fixed $q_0$ these give information $I_{\rm phase}=\alpha^2/\sigma^2+c^2/b_*$. A single BAOAB position is $q_0+(t/2)((1+\alpha)v_0+\sigma\xi)$ and gives $I_{\rm step}=(1+\alpha)^2/\sigma^2=2/c$.
Since $c'=(1-c^2)/2$ as a function of $t$, the function $t-2c-2c^3/3$ vanishes at zero and has derivative $c^4>0$. As $0<c<1$,
\[
 I_{\rm phase}<\frac{(1-c)^2+3}{2c}<\frac{2}{c}=I_{\rm step}.
\]
Whitening and orthogonal projection reduce either experiment to a normal observation with mean $v_0$ and variance $1/I$, plus independent parameter-free noise. Add the variance difference to the more precise observation and restore the orthogonal noise to simulate the exact state. The reverse is impossible because the more precise normal has strictly smaller error for every pair of distinct velocities.

For unknown $q_0$ and a visible tail, put $\theta=q_0+a v_0$. The numerical record is equivalent to observing
\[
 \theta\ \text{exactly},\qquad (q_1-\theta)/b=\alpha v_0+\sigma\xi.
\]
Indeed, \eqref{eq:read} generates the rest from these two observations and fresh noise. For $a=c$ the two observations generate the exact state by adding the independent residual. In the other direction every two exact laws are equivalent, whereas different $\theta$ give singular numerical laws.

If $a\ne c$, change $v_0$ by $d\ne0$ and $q_0$ by $-ad$. For any tail the numerical squared distance is $\alpha^2d^2/\sigma^2$. The exact experiment adds the strictly positive $(c-a)^2d^2/b_*$. BAOAB has $a=t/2>c$ and a visible tail at every positive lag, proving the second assertion.

For a finite tail sum $H$ the loss has an explicit size, valid for every first split. Change the velocity by one and $\theta$ by $s=-\alpha b/(1+b^2\sigma^2H)$. The numerical squared distance becomes
\[
 \left(\frac{\alpha}{\sigma}+\frac{s}{b\sigma}\right)^2+s^2H
 =\frac{\alpha^2}{\sigma^2}
  -\frac{\alpha^2}{\sigma^2(1+b^2\sigma^2H)}.
\]
This falls strictly below the squared distance for the exact terminal velocity alone. Thus visibility is necessary even when $a=c$.
\end{proof}

\topic{A fixed grid and a cluster of times.}
For known $q_0$ even the infinite exact position sequence at
$t,2t,\ldots$ is strictly less informative than the first phase.
Write $z=\sqrt{t/(t-2c)}$. The grid information above is $z-1$, and
\[
 I_{\rm phase}-(z-1)=\frac{(cz-1)^2}{2c}>0.
\]
Indeed $cz>1$ is equivalent to $t<2c/(1-c^2)=\sinh t$.
The same Gaussian comparison therefore orders all three experiments
strictly, with the single numerical position first and the grid last.

All the conclusions of Theorem~\ref{thm:advantage}
hold with the exact future replaced by positions alone at times
$t+u_n$ for any deterministic sequence of nonnegative offsets
containing arbitrarily small positive values. For each $k\ge1$
select the first offset in $(0,1/k)$. Continuity gives $Q_t$
as a limit and the right difference quotients then give $V_t$.
These limits define a common measurable rule, with a fixed default
on failure. Errors $o(u_n)$ along the selected observations also
permit recovery. In the exact case the recovered state simulates
the future, and the path supplies the samples by evaluation.
At zero delay the same rule recovers both launch coordinates.

At $t=1$ with known position, the information values are $4.328$ for one numerical position and $3.132$ for the entire delayed exact phase. For velocities one equilibrium standard deviation $1/\sqrt2$ apart the respective optimal errors are $0.231$ and $0.266$. This is excess information introduced by discretization. It provides no evidence of increased simulation fidelity.

\section{Random timing produces a distribution of exponents}
\label{sec:disorder}
Take a fixed total drift $h$ and let $a_n=hr_n/(1+r_n)$ and $b_n=h/(1+r_n)$. Draw the schedule independently of the bath and reveal it. Randomness in $J_N$ below comes entirely from the choice of schedule. The two launch hypotheses always use the same schedule. We do not integrate out unknown time steps.

Write $X_n=\log r_n$ and $S_k=\sum_{n=0}^{k-1}X_n$, with $S_0=0$. With no second displacement, \eqref{eq:riccati} gives
\begin{equation}\label{eq:walk}
 J_N=\sum_{k=0}^{N-1}(r_k+\alpha)^2\exp(2S_k).
\end{equation}
For bounded iid $X_n$, negative mean gives a finite ceiling and positive mean gives exponential growth by the strong law. At zero mean and positive variance the walk reaches arbitrarily high levels almost surely, so recovery holds. In fact at zero mean and variance $v>0$, $\log J_N/(2\sqrt{Nv})$ converges in law to the maximum of standard Brownian motion on $[0,1]$ by the invariance principle. The difference of $\tfrac12\log J_N$ and $\max_{k<N}S_k$ is $O(\log(N+1))$.

A second displacement changes the maximum into a competition between two exits. Put $\epsilon=\exp(-L)$ and
\[
 U_N(L)=\frac{\log J_N}{2L},\qquad N\in\{1,2,\ldots,\infty\}.
\]
The constant midpoint has $U_\infty(L)\to1/2$. Randomizing about the same logarithmic center gives a different answer.

\begin{theorem}[Random precision exponent]\label{thm:uniform}
Let $X_n$ be iid with $|X_n|\le K$, $\E X_n=0$ and $\Var X_n=v>0$. For $L\to\infty$, uniformly in $N\ge\lceil L^3\rceil+1$ including infinity,
\[
 \sup_{x\in\R}\left|\Prob\{U_N(L)\le x\}-\min(1,\max(0,x))\right|
     =O\left(\frac{\log L}{L}\right).
\]
Thus $\log J_\infty/\log(1/\epsilon)$ converges in law to the uniform distribution on $[0,2]$. For any fixed $c>1$, on almost every \emph{single} infinite schedule the empirical distribution of $U_\infty(c^n)$, $1\le n\le m$, converges weakly to the uniform law on $[0,1]$ as $m\to\infty$.
\end{theorem}

A consequence at the scale of a decision is particularly simple. Take normalized launch velocities separated by $\epsilon^x$, $0<x<1$. Conditional on the clock the optimal error is $\Phi(-\exp(L(U_N-x))/2)$. Its average over clocks tends to $x/2$. Indeed outside an arbitrarily small interval around $x$ the error approaches either $1/2$ or zero uniformly. For the \emph{infinite} midpoint record, \eqref{eq:phases} gives zero for $x<1/2$, $\Phi(-\sqrt{1+\alpha}/2)$ at $x=1/2$ and $1/2$ for $x>1/2$. The length matters. At the allowed horizon $N=\lceil L^3\rceil+1$ we have $N\epsilon\to0$. Equation~\eqref{eq:window} then gives $J_N\sim N(1+\alpha)^2$ at the midpoint, so its error tends to $1/2$ for every $x>0$.

\subsection{From the recursion to an exit problem}
For a list of ratios define
\[
 W(\varnothing)=0,\qquad
 W(r,\text{tail})=\max\{1,r^2\min(W(\text{tail}),1/e)\},\qquad e=\epsilon^2>0 .
\]
Use $W_N$ for the first $N$ ratios. The empty list has zero weight, so the last ratio in a nonempty list produces $W_1=1$.

\begin{lemma}[Deterministic comparison]\label{lem:compare}
Suppose $C\ge1$ satisfies $(r+\alpha)^2\le C$ and $1+e\le C(r+\alpha)^2$ at every step. For $N\ge1$,
\[
 (CN)^{-1}W_N\le J_N\le CN W_N.
\]
One $C$ works for all $L>0$ and $|\log r|\le K$.
\end{lemma}
\begin{proof}
For $x\ge0$ the minimization in Theorem~\ref{thm:rec} gives
\[
 T_r(x)\le g+r^2\min(x,1/e),\qquad
 T_r(x)\ge 1/C,\qquad T_r(x)(1+ex)\ge r^2x ,
 \quad g=(r+\alpha)^2 .
\]
For the upper bounds try $y=-r$ and $y=0$ at $d=1$. For the lower bounds discard respectively the remaining cost or the velocity term before minimizing. For length one the comparison follows. Suppose a nonempty tail has length $n$, information $x$ and weight $w$. Put $m=\min(w,1/e)$. Then $\min(x,1/e)\le n C m$ and
\[
 m(1+ex)\le n C x+x .
\]
Using the upper bound gives $T_r(x)\le(n+1)C\max(1,r^2m)$. Multiplying the last display by $r^2$ and using the lower bounds gives $\max(1,r^2m)\le(n+1)CT_r(x)$.
\end{proof}

Set $b_N=\frac12\log W_N$. The recursion starts at zero for one step, then works backwards by $b\mapsto \max(0,X_n+\min(L,b))$. For $0<x<1$,
\begin{equation}\label{eq:exit}
 b_N\ge xL
 \quad\Longleftrightarrow\quad
 \exists k<N:\ S_k\ge xL,\quad \min_{0\le j\le k}S_j\ge(x-1)L .
\end{equation}
To check this, propagate the required threshold forward. After $j$ ratios the outstanding amount is $xL-S_j$. A nonpositive amount succeeds immediately. An amount greater than $L$ fails because the next value is clipped at $L$. A remaining positive requirement at the one-step base fails. A tie at the lower endpoint is still admissible, a distinction for discrete clocks.

\begin{proof}[Proof of Theorem~\ref{thm:uniform}]
Let $\tau$ be the first $k$ with $S_k\ge xL$ or $S_k<(x-1)L$. Stop $S_k^2-vk$ at $\tau\wedge n$. Bounded overshoot gives $\E\tau\le(L+K)^2/v$. Stopping $S_k$ itself and passing to the limit gives $\E S_\tau=0$, hence the upper exit event $A_L(x)$ satisfies
\[
 |\Prob(A_L(x))-(1-x)|\le K/L.
\]
These estimates also prove the earlier assertion about unbounded maxima by keeping the upper target fixed and moving the lower one to $-\infty$.

Let $M=\lceil L^3\rceil+1$. Except with probability $O(1/L)$ the exit occurs before $M$. On upper exit \eqref{eq:exit} gives $J_N\ge J_M\ge\exp(2xL)/(CM)$ for all $N\ge M$. A finite-prefix upper bound alone would leave the infinite continuation uncontrolled. On lower exit, use $y=-r_nd$ until the step ending at $\tau$, and on that step set $y=0$. All later costs vanish. The velocity costs through that step total at most $C\tau\exp(2xL)$ since the incoming gaps have magnitudes $\exp(S_j)$, $j<\tau$. The last displacement cost is $\exp(2S_\tau+2L)\le\exp(2xL)$. Hence
\[
 A_L(x)\ \Longrightarrow\ U_N\ge x-\delta_L,\qquad
 A_L(x)^c\ \Longrightarrow\ U_N\le x+\delta_L,\qquad
 \delta_L=\frac{\log(CM+1)}{2L},
\]
on $\tau<M$. Use these implications at $x\pm 2\delta_L$ in the interior and monotonicity near and beyond the endpoints. This proves the uniform distribution estimate.

For the fixed-schedule assertion fix rational $x\in(0,1)$, put $L_n=c^n$ and write $I_n=\mathbf 1_{A_{L_n}(x)}$. For $m>n$ sufficiently far apart, $\min(x,1-x)L_m>L_n+K$. The larger interval then contains the entire walk through the smaller exit time $\tau_n$. Restarting there and using the same overshoot estimate gives
\[
 \Prob(A_{L_m}(x)\mid\mathcal F_{\tau_n})
 =1-x+S_{\tau_n}/L_m+O(K/L_m).
\]
Consequently $|\operatorname{Cov}(I_n,I_m)|\le C_x c^{n-m}$ after enlarging the constant for bounded gaps. The variance of the first $m$ indicators' average is $O_x(1/m)$. Chebyshev along the squares, Borel--Cantelli and boundedness between consecutive squares give limiting frequency $1-x$. Also $\tau_n<\lceil L_n^3\rceil+1$ eventually almost surely by the summable tail estimate. Intersect over rational $x$ and squeeze with nearby rational thresholds. The comparison above transfers these frequencies to $U_\infty(L_n)$.
\end{proof}

\subsection{Two noise levels on the same schedule}
The one-level limit has a precedent in the stationary random-matrix result of De Moor, Sadel and Schulz-Baldes \cite[Theorem~3]{DMS}. We give the change of variables in Section~\ref{sec:storage}. A marginal distribution alone leaves open how much a particular schedule benefits when the second displacement is reduced. The next law answers that question.

\begin{theorem}[Two scales]\label{thm:jointscales}
Under the centered assumptions of Theorem~\ref{thm:uniform}, fix $c>1$. On the same clock, the pair $(U_\infty(L),U_\infty(cL))$ converges in law to $(X,Y)$ with $X$ uniform on $[0,1]$. Given $X=x$, put $a=x/c$, $b=1-(1-x)/c$. Then
\[
 \mathcal L(Y\mid X=x)=
 \frac{1-x}{c}\,\delta_a+\mathbf 1_{(a,b)}(y)\,dy+\frac{x}{c}\,\delta_b .
\]
The continuous part has density one on its interval. The same limit holds with a common finite horizon $N$ if $N/L^2\to\infty$.
\end{theorem}
\begin{proof}
For $0<x,y<1$ compare the exit intervals $[(x-1)L,xL)$ and $[c(y-1)L,cyL)$. For fixed thresholds the corresponding upper exit indicators agree with the tests $U\ge x$ and $U\ge y$ up to events of probability tending to zero. Indeed the proof above bounds a discrepancy by a late exit or a shrinking neighborhood of the threshold, which has vanishing mass by the continuous marginal limit. For finite horizons use $M=\min(N,\lceil L^3\rceil+1)$ in that proof.

There is a common calculation for all orderings of the four boundaries. Write $Z_I(n)$ for the sum at $n$ stopped on first leaving a half-open interval $I$ and let $I,J$ be the two intervals above. For every integer $n\ge0$,
\begin{equation}\label{eq:meet}
 \E[Z_I(n)Z_J(n)] = \E[Z_{I\cap J}(n)^2].
\end{equation}
Both sides start at zero. The increment of either expectation is $v$ times the probability that both walks are still running just before the step. The mixed terms vanish by centering and independence. This argument also works with a step-dependent variance common to the two walks.

Take $n=M-1$. Write $p=\min(x,cy)$ and $q=\min(1-x,c(1-y))$. The intersection has endpoints $-qL,pL$. Its stopped sum has mean zero, bounded overshoot, and probability $O(L^2/n)$ of no exit. Hence its second moment divided by $L^2$ tends to $pq$, by expanding $(Z_{I\cap J}(n)/L+q)(Z_{I\cap J}(n)/L-p)$. Likewise the upper exit indicators differ in mean square by $o(1)$ from $1-x+Z_I(n)/L$ and $1-y+Z_J(n)/(cL)$. These approximants are bounded. Applying \eqref{eq:meet} gives joint survival $(1-x)(1-y)+pq/c$, or equivalently
\[
 \Prob(X\ge x,Y\ge y)=
 \begin{cases}
  1-x & cy\le x,\\
  (1-x)(1-y+x/c) & x<cy<x+c-1,\\
  1-y & cy\ge x+c-1 .
 \end{cases}
\]
This continuous function determines the joint limit. Its negative derivative in $x$ in the middle region is $1-y+(2x-1)/c$. The jumps of this conditional survival function at $x/c$ and $1-(1-x)/c$ give the displayed endpoint masses.
\end{proof}

\begin{figure}[htbp]
\centering
\includegraphics[width=\linewidth]{paired.pdf}
\caption{\textbf{The two-scale prediction.} Each dot pairs the same schedule at two amplitudes. The two lines carry singular mass in the limit. The right panel compares the empirical gain with the limiting cdf including both endpoint jumps. The 4,096 clocks use the simulation protocol of Figure~\ref{fig:clocks}.}
\label{fig:paired}
\end{figure}

For instance, squaring the noise amplitude corresponds to $c=2$. On the scale of logarithmic information, the gain
\[
 G_L=\frac{\log J_\infty(\epsilon^c)-\log J_\infty(\epsilon)}
                {2(c-1)\log(1/\epsilon)}
 \ \Longrightarrow\ \frac{cY-X}{c-1}
\]
uses the argument of $J_\infty$ here to indicate the noise amplitude. The bounds $0\le G_L\le1$ hold even at finite horizons. Indeed every candidate cost in the minimization increases by a factor between one and $\epsilon^{-2(c-1)}$, and these bounds survive minimization and passage to the limit. The limiting law assigns mass $1/(2c)$ to each of zero and one, with the remaining mass uniform between them. At $c=2$, one quarter of the mass sits at each extreme. An atom at zero means subleading logarithmic gain. It does not say that two finite positive precisions are equal. In Figure~\ref{fig:paired}, the fractions below $0.05$ and above $0.95$ are $0.268$ and $0.270$, against a limiting $0.275$ each.

\subsection{Bias and observation length}
The uniform law belongs to a one-parameter family. Let $X_n=Z_n+\mu/L$ where the $Z_n$ obey the centered hypotheses of Theorem~\ref{thm:uniform}. For fixed $\mu\ne0$ and horizons as in the theorem the limiting density on $0<x<1$ is
\begin{equation}\label{eq:tilt}
 \frac{\beta\,\exp(\beta x)}{\exp(\beta)-1},\qquad \beta=2\mu/v.
\end{equation}
Indeed, stopping $S_k-\mu k/L$ at $\tau\wedge n$ gives $\E\tau=O(L^2)$ using the absolute bound on the stopped position. Strict convexity and Taylor expansion give a nonzero root of $\E\exp(t_L X_0)=1$ with $t_L=-2\mu/(vL)+O(L^{-2})$. To see this, divide the expansion minus one by $t$ and solve $\mu/L+(v+O(L^{-2}))t/2+O(t^2)=0$ near zero. Stop $\exp(t_LS_k)$ at exit. Bounded overshoot then gives upper probability converging to $(\exp(\beta)-\exp(\beta x))/(\exp(\beta)-1)$. The same deterministic estimates transfer this to precision.

The power three in the horizon bound is convenient for the rate. The limit alone holds for $N/L^2\to\infty$, by using $M=\min(N,\lceil L^3\rceil+1)$ in the proof. At $N/L^2\to t\in(0,\infty)$ the limiting upper tail at $x\in(0,1)$ is the probability that $\sqrt v\,B_s+\mu s$ reaches $x$ before $x-1$ and by time $t$, with $B$ standard Brownian motion. Indeed the rescaled polygonal walks converge on compact time intervals by the functional central limit theorem. Almost surely a Brownian path crosses the first boundary immediately after hitting it, never hits both endpoints simultaneously, and has no first hit exactly at $t$ since its value there has a density. These facts give continuity of the exit decision almost surely. Equation~\eqref{eq:exit} and the $O(\log N/L)$ comparison finish the argument.

\subsection{Halving the noise on a single schedule}
\label{sec:response}
Squaring $\epsilon$ probes a large change in noise. What happens if we merely halve it? The logarithmic error in Lemma~\ref{lem:compare} is too large to decide this. At constant midpoint timing the information doubles asymptotically. At random timing the same change can be almost useless or nearly quadruple the information. The choice between these outcomes persists over a random interval of noise levels.

Write $J_N(\epsilon)$ with the amplitude explicit. Set
\[
 F_N(s)=\tfrac12\log J_N(\exp(-s)),\qquad
 D_N(s)=F_N'(s),\qquad H_L(c)=F_N(cL)/L .
\]
We use the same clock for every $c$. Here we only need a functional central limit theorem for the clock. Assume that for some $v>0$ the piecewise linear interpolation of $S_j/L$ at times $jv/L^2$ converges in law on compact time intervals to standard Brownian motion $B$. For instance $X_n=Z_n+\lambda Z_{n-1}$ works for centered iid finite-variance $Z_n$ of positive variance, $\lambda\ne-1$, with $v=(1+\lambda)^2\Var Z_0$. The boundary terms divided by $L$ vanish uniformly in probability over $O(L^2)$ indices since $u^2\Prob(|Z_0|>u)\to0$.

For $c>0$ stop $B$ the first time $\tau_c$ that its running maximum minus its minimum reaches $c$. Let $A(c)$ be that maximum. Let $I(c)$ be one if the upper end is expanding and zero if the lower end is expanding, using the outgoing choice at switches. The proof supplement uses incoming signs at first attainment. The two choices agree almost everywhere in range and almost surely at every fixed positive level.

\begin{theorem}[Information and its marginal response]\label{thm:response}
Under the preceding invariance principle, let $L\to\infty$ with $N/L^2\to\infty$, allowing $N=\infty$. Jointly on compact intervals in $0<c<\infty$,
\[
 H_L\Longrightarrow A\quad\text{in the uniform norm},\qquad
 D_N(L\,\cdot\,)\Longrightarrow I\quad\text{in }L^1 .
\]
The following limits hold jointly with the curves over any countable family of prescribed pairs $(c,k)$ with $c,k>0$. At each pair $H_L(c)\Longrightarrow A(c)$, $D_N(Lc)\Longrightarrow I(c)$ and
\[
 \boxed{\quad\frac{J_N(\exp(-cL)/k)}{J_N(\exp(-cL))}
       \ \Longrightarrow\ k^{2I(c)}.\quad}
\]
The curve $A$ has slope $I$ between switches. In $\log c$ the slope alternates between zero and one at the points of a rate-one Poisson process, with a fair choice at each fixed level.
\end{theorem}

In particular, at a single scale the limit for $k=2$ puts equal probability on $1$ and $4$. For two scales $c<d$, the probability of different limiting responses is the probability of an odd number of switches,
\[
 \Prob\{I(c)\ne I(d)\}=\tfrac12\big(1-(c/d)^2\big).
\]
Thus the responses disagree with probability $3/8$ when the second amplitude is the square of the first. These probabilities describe the distribution over revealed schedules.

\topic{Brownian precedent.}
The Poisson law for switching ranges is classical \cite{Vallois,TV}. The step needed here is to transfer the growing endpoint to the local change in the actual information. Convergence of the logarithm divided by $L$ alone would lose this quantity.

\topic{A deterministic bound for the slope error.}
Fix $0<b<d$ and let $m$ be the number of switches in $(b,d)$. For the curves above,
\[
 \int_b^d |D_N(Lc)-I(c)|\,dc
 \le 2(m+1)\,\sup_{b\le c\le d}|H_L(c)-A(c)|.
\]
Indeed $H_L'(c)=D_N(Lc)$ lies in $[0,1]$ by the cost comparison and differentiability proved below. Cut $[b,d]$ at the switches. On each resulting interval $[u,w]$, $A'=I$ is either zero or one in the interior. Hence $D_N(Lc)-I(c)$ has a fixed sign there. Its absolute integral is exactly $|(H_L-A)(w)-(H_L-A)(u)|$. Summing gives the bound. Switch values themselves do not affect the integral. This estimate controls the whole slope curve in $L^1$. The gain at a single scale still needs a local argument.

\topic{The joint observation.}
For a countable list $(c_i,k_i)_{i\in\mathcal I}$ the space is
\[
 C([b,d])\times L^1((b,d])\times(\R^3)^{\mathcal I}.
\]
Each triple records height, slope and gain at a scale that may lie outside $[b,d]$. The triples carry the product topology. The separate slope readings matter since an $L^1$ class has no specified point values. The incoming and outgoing signs agree simultaneously almost surely at all prescribed scales.

\clearpage
\begin{proof}[Proof of Theorem~\ref{thm:response}]
Couple the interpolated walks to $B$ with almost sure locally uniform convergence by the Skorokhod representation theorem, along any sequence $L\to\infty$. On bounded time intervals $\max |X_j|=o(L)$ by continuity. Fix a deterministic $c>0$ and take $s=cL+O(1)$. Write $M=A(c)$ and $m=M-c$. Almost surely $m<0<M$. At the stopping time the path reaches one endpoint and immediately crosses it.

Use the normalized gaps from Theorem~\ref{thm:rec} and put $d_i=(-1)^i\exp(S_i)z_i$, $z_0=1$. For finite $N$, $J_N(\exp(-s))$ is the minimum of $P+Q$, where
\[
 P=\sum_{i=0}^{N-1}\exp(2S_i)(\alpha z_i+r_i z_{i+1})^2,\qquad
 Q=\exp(2s)\sum_{j=1}^N\exp(2S_j)(z_j-z_{j-1})^2 .
\]
The minimizer is unique by strict convexity. Differentiating at the minimum gives $D_N=Q/J_N$. Two estimates hold there. With $R_j=\sum_{\ell=1}^j\exp(-2S_\ell)$, Cauchy--Schwarz and one-step minimization give
\[
 |1-z_j|^2\le Q\exp(-2s)R_j,\qquad
 J_N\ge\frac{(r_i+\alpha)^2\exp(2S_i)}{1+\exp(-2s)}z_i^2\qquad (i<N).
\]
Below, times $u,h$ in subscripts or sums stand for indices $\lfloor uL^2/v\rfloor,\lfloor hL^2/v\rfloor$. Eventually $N>h$ in this convention. Sums over such intervals have only $O(L^2)$ terms.

\topic{Lower endpoint.}
Choose $0<u<\tau_c<h$ and $\delta>0$ with
\[
 \min_{[0,u]}B>m+\delta,\quad \max_{[u,h]}B<M-\delta,\quad B_h<m-\delta.
\]
Indeed the maximum has already occurred, the minimum has not been reached before $\tau_c$, and $h$ may be taken arbitrarily close to $\tau_c$. Set $P_u=\sum_{i<u}(r_i+\alpha)^2\exp(2S_i)=\exp(2ML+o(L))$. Trying $z_j=1$ for $j<h$ and zero thereafter gives $J_N\le(1+o(1))P_u$. The extra velocity terms and the jump cost at $h$ are exponentially smaller. The first estimate forces $z_j=1+o(1)$ uniformly through $u$ since $M-c=m$. Positivity of both coefficients gives $P\ge(1-o(1))P_u$. Thus $J_N\sim P_u$ and $D_N\to0$.

\topic{Upper endpoint.}
Now choose $0<u<\tau_c<h$ and $\delta>0$ with
\[
 \max_{[0,u]}B<M-\delta,\quad \min_{[u,h]}B>m+\delta,\quad B_h>M+\delta.
\]
Then $R_h\sim R_u=\exp(-2mL+o(L))$. Take $z_j=1-R_j/R_u$ through $u$, then zero. This gives $Q=\exp(2s)/R_u$ and exponentially smaller $P$. The second estimate at $h$ forces $z_h=o(1)$ for the minimizer. Hence $Q\ge\exp(2s)(1-z_h)^2/R_h$, so $J_N\sim\exp(2s)/R_u$ and $D_N\to1$. In both cases the relative estimates are uniform over bounded offsets in $s$ and all $N>h$. Comparing offsets $0$ and $\log k$ proves the fixed-factor assertion.

\clearpage
\topic{Infinite records.}
For fixed $s$, these uniform estimates pass to the limit in $N$. To pass derivatives too, diagonalize the covariance of the adjusted displacements at zero displacement noise, in units of $\sigma$. This gives $J_N=\sum_j w_j/(\lambda_j+\exp(-2s))$ with $w_j\ge0$, $\lambda_j>0$ independent of $s$. Then $D_N$ is the average of $p_j=\exp(-2s)/(\lambda_j+\exp(-2s))$ under weights proportional to the summands. Its derivative is $-2\E[p(1-p)]+2\Var(p)$ under these weights, uniformly bounded. Thus every subsequence has a locally uniformly convergent subsequence of derivatives. Integrating identifies its limit with $F_\infty'$, since $F_N$ converges pointwise. This proves the derivative assertion also for infinite records.

\topic{Joint convergence.}
The two cases give $H_L(c)\to A(c)$, $D_N(cL)\to I(c)$ and the stated gain limit almost surely in the coupling at each fixed pair. Intersect over the prescribed pairs and all rational $c>0$ with $k=2$. The curves $H_L$ are nondecreasing and 1-Lipschitz by cost comparison. So is $A$, since a range increase splits between the two endpoints. Hence convergence of heights is uniform on compact intervals. The deterministic bound above gives $L^1$ convergence once we establish local finiteness of the switches.

\topic{Switches.}
For completeness, start at range $c$ with the upper end active. Until the old minimum is hit only the maximum grows. For $d>c$ the chance of reaching range $d$ before that hit is $c/d$ by Brownian exit probabilities. When the old minimum is hit, the lower end immediately grows. Restart there by the strong Markov property, now with reversed sign. Thus the successive gaps in log range are independent mean-one exponentials. At a switching range the first attainment records the previous endpoint. Taking the outgoing version changes no deterministic-level law. Reflection gives the fair initial sign.
\end{proof}

\topic{What the last measurement misses.}
Put $Y_t=\exp(-t)A(\exp t)$ and $I_t=I(\exp t)$. Brownian scaling makes the pair stationary, and $Y_t'=I_t-Y_t$ away from switches. For every continuously differentiable $f$ on $[0,1]$, differentiating $\E f(Y_t)$ gives $\E[f'(Y_t)(I_t-Y_t)]=0$, so $\Prob(I_t=1\mid Y_t)=Y_t$. The marginal $Y_t$ is uniform by Theorem~\ref{thm:uniform} applied to any one admissible iid clock and the common Brownian limit. In the limiting experiment, given exponent $Y_t=x$, the conditional probability of a fourfold gain on halving the noise is $x$. The past curve already determines the active endpoint by its left derivative. The future right derivative reveals it as well. Thus $Y$ alone is not Markov, while the pair $(Y,I)$ is.

The same argument explains the two atoms in Theorem~\ref{thm:jointscales}. With probability $1/c$ there is no switch between ranges $1$ and $c$. Then the limiting normalized gain equals the initial slope. Any switch strictly inside this interval produces a gain strictly between zero and one.

\topic{A consequence for estimating the launch velocity.}
At known initial position the Gaussian experiment has minimax root mean squared error $1/\sqrt{J_N}$ in units of $\sigma$. At finite horizons the projection estimator attains it. With a centered Gaussian prior of precision $a>0$, the posterior variance is $1/(J_N+a)$. This also holds for the full record by convergence of conditional moments. Let $a$ decrease to zero for a lower bound, and use arbitrarily long prefixes for the matching upper bound. Halving the displacement amplitude therefore either leaves that error nearly unchanged or cuts it nearly in half in the limit. At fixed midpoint timing the limiting factor is $1/\sqrt{2}$ when the record is long enough to reach the ceiling in \eqref{eq:phases}. This calculation concerns an extra independent noise in the integrator. Changing the precision of a saved file has a separate threshold.

\clearpage
\subsection{A numerical check across five noise levels}
\begin{figure}[htbp]
\centering
\includegraphics[width=\linewidth]{response.pdf}
\caption{\textbf{One change in amplitude, two possible limiting gains.}
The ordinate in A and the abscissa in B are $J_N(\epsilon/2)/J_N(\epsilon)$. \textbf{A} The first four schedules in the sample, each evaluated at 385 equally spaced values of $s=\log(1/\epsilon)$. At finite length the curves are smooth. \textbf{B} The empirical distribution across 4,096 independent schedules. The dashed line is the limiting cdf.}
\label{fig:response}
\end{figure}

We drew $N=32{,}768$ independent fair log ratios in $\{-1,1\}$ per schedule, with $\alpha=0.7$ and NumPy seed 891163. At $s_i=16q^i$, $q=\sqrt{2}$, $i=0,\ldots,4$, we classified a response as high when the ratio exceeded two. Each comparison uses the same schedule. The table counts changes in that classification between two levels. Multiple switches between them can cancel.
\begin{center}
\small
\begin{tabular}{@{}llc@{}}
\toprule
Event & Counts out of 4,096 by starting index & Limiting probability\\
\midrule
High response & 2005,\ 1999,\ 2026,\ 2036,\ 2039 & $1/2$\\
Change from $s_i$ to $qs_i$ & 1064,\ 1019,\ 984,\ 1075 & $1/4$\\
Change from $s_i$ to $2s_i$ & 1597,\ 1507,\ 1545 & $3/8$\\
\bottomrule
\end{tabular}
\end{center}

A check without a classification threshold uses all five levels. Define
\[
 Z_i=2\frac{F_N(s_{i+1})-F_N(s_i)}{s_{i+1}-s_i}-1,\quad 0\le i<4 .
\]
As the starting level grows in the regime of Theorem~\ref{thm:response}, each $Z_i$ converges jointly to the average of $2I-1$ over $[q^i,q^{i+1}]$. These variables are bounded by one in magnitude. At ordered points $a<b<c<d$ the expected product of the four signs is $(a/b)^2(c/d)^2$ by independent Poisson increments. Integrating over the four blocks gives
\[
 \lim\E[Z_0Z_1Z_2Z_3]
 =\left(\frac{\int_1^q a^2\,da\int_q^{q^2}b^{-2}\,db}{(q-1)(q^2-q)}\right)^2
 =\left(\frac{1+q+q^2}{3q^3}\right)^2\approx 0.27063
\]
The sample mean was $0.26234$, with estimated Monte Carlo standard error $0.00888$ using one product per independent schedule. This comparison leaves finite-level bias unestimated.

\clearpage
\topic{What the order of eight steps can change.}
The two extreme heights of a log ratio walk ignore the order of its
excursions. Even a list of \emph{every} visited height, with multiplicity,
can lose information about the response. Here is an explicit construction
for the same position law as Theorem~\ref{thm:rec}.

Fix $\alpha\ge0$, $D=1+\alpha^2$, $0<z<1$ and a common displacement
variance $\epsilon^2=z^4/D$. Put $b=D/z^2$ and write
$L(r)=(r,1/r)$ for a pair of steps. Consider
\[
 U=L(1/z),\qquad V=L(z),\qquad U_2=L(1/z^2),\qquad V_2=L(z^2).
\]
Compare the words $U V U_2 V_2$ and $V U V_2 U_2$. Each pair returns
the walk to height zero. The two words have identical multisets of
ratios and visited heights, and the same final height. They also have
the same two unrestricted sums from the comparison argument. In fact
the contributions of one pair to the signal sum and the
variance-weighted reciprocal sum are
\[
 W(r)=D(1+r^2)+4\alpha r,\qquad Q(r)=\epsilon^2(1+r^{-2}).
\]

Write $J(t)=J_8(\epsilon/\sqrt t)$, so halving the amplitude changes
$t=1$ to $t=4$. The limits for fixed $t>0$ as $z\downarrow0$ are
\begin{center}
\begin{tabular}{@{}lccc@{}}
\toprule
Order & $J(t)/b$ & $tJ'(t)/J(t)$ & $J(4)/J(1)$\\
\midrule
$U V U_2 V_2$ & $1+t$ & $t/(1+t)$ & $5/2$\\[3pt]
$V U V_2 U_2$ & $t/(1+t)$ & $1/(1+t)$ & $8/5$\\
\bottomrule
\end{tabular}
\end{center}

The mechanism is visible at the first pair. In units of $b$, prepending
$U$ adds one to a finite limiting tail value $x$. Prepending $V$
sends it to $tx/(t+x)$. The remaining three pairs force the respective
inputs $t$ and $1$. Sections 7--8 of the proof supplement derive
these limits and the derivatives by bounding every continuation.

At $t=1$ both limiting slopes equal $1/2$. The slopes then move in
opposite directions. The baseline informations already differ, so
the example concerns the loss of order in the schedule summaries.
The ratios grow without bound along this family. The example has a
fixed number of steps and makes no appeal to a random-clock limit.

\clearpage
\section{What survives recording?}
\label{sec:storage}
\begin{figure}[htbp]
\centering
\includegraphics[width=\linewidth]{transition.pdf}
\caption{\textbf{Two ways to approach the transition.}
\textbf{A} The theoretical limit of $J_N/[N(1+\alpha)^2]$ in \eqref{eq:window}, on a log scale. Here $z$ is the limiting scaled displacement noise.
\textbf{B} Empirical distribution of $U_N(L)$ on the same 4,096 schedules for both noise levels. Each of the 32,768 log ratios is independently $+1$ or $-1$ with equal probability. The diagonal is the limiting cdf, extended by zero and one outside the unit interval.}
\label{fig:clocks}
\end{figure}

\topic{Finite checks.}
For Figure~\ref{fig:clocks}B we used $\alpha=0.7$ and iterated \eqref{eq:riccati} with NumPy seed 274109. At $L=16$ and $64$, the empirical cdf distances from the uniform law were $0.02766$ and $0.01628$. The respective median exponents were $0.510$ and $0.512$. These are descriptive checks at finite horizons. The asymptotic theorem does not supply a small error guarantee at those particular horizons.

A second implementation propagated the initial signal and all independent noise directions in a free trajectory, then solved the least-norm system directly. Across 100 settings its largest discrepancy relative to the recursion was below $7\times10^{-13}$. We also compared 77 constant schedules to \eqref{eq:closed} and tested \eqref{eq:exit} and Lemma~\ref{lem:compare} on all 2,046 binary schedules through ten steps at $L=1,2,4$, including endpoint ties. The calculations test the formulas. They contain no measured molecular trajectories.

\subsection{The two extrema of the same walk}
There is an exact connection to a disordered spin chain. For $N\ge2$ give the last spin a fixed boundary condition and use the ratio of transverse field to interaction
\[
 h_j/J_j^{\rm spin}=r_{j-1}\frac{r_j+\alpha}{r_{j-1}+\alpha},\qquad 1\le j<N .
\]
The standard surface magnetization formula \cite[Eq.~(2.10)]{IR} is $m_s^{-2}=1+\sum_{k=1}^{N-1}\prod_{j=1}^k(h_j/J_j^{\rm spin})^2$. Telescoping and \eqref{eq:walk} give the exact identity $m_s=(r_0+\alpha)/\sqrt{J_N}$ at zero displacement noise. The spin ratios here generally share adjacent clock variables. The identity concerns a boundary statistic. It implies no thermodynamic transition in the simulated molecule.

With positive displacement noise the matrix for \eqref{eq:riccati} acting on the rescaled precision $\epsilon J$ becomes
\[
 \begin{pmatrix}r^2+\epsilon^2\alpha^2&\epsilon(r+\alpha)^2\\
 \epsilon&1+\epsilon^2\end{pmatrix}.
\]
Centered log ratios balance the diagonal growth at $\epsilon=0$. Related transfer products occur in random-field Ising models \cite{GG,CGGH}. In fact the \emph{stationary marginal} in Theorem~\ref{thm:uniform} has a direct antecedent. Divide this matrix by $r-\epsilon^2\alpha$, positive uniformly for small $\epsilon$. Factoring out $\operatorname{diag}(r,1/r)$ on the right leaves the identity plus
\[
 \epsilon\begin{pmatrix}0&(r+\alpha)^2\\r^{-2}&0\end{pmatrix}
 +O(\epsilon^2).
\]
Both off-diagonal coefficients are uniformly positive. This is the confined case of De Moor, Sadel and Schulz-Baldes \cite[Eqs.~(1), (7)--(9), Theorem~3]{DMS}. The law of $\epsilon J_\infty$ is stationary by independence of the first ratio and the tail. Strict positivity gives a unique stationary direction in the positive cone by projective contraction for each fixed small $\epsilon$. In their coordinates $x=-\epsilon J_\infty$, $z=1-2U_\infty$. Their uniform law on interior intervals of $(-1,1)$ thus already gives the uniform weak limit. Our comparison provides a direct finite-horizon bound, couples noise scales on the same schedule and gives a testing interpretation. We make no claim of priority for the stationary uniform law.

The \emph{opposite} extremum matters for storage. Return to exact dynamics with no extra displacement, $a_n+b_n=h$, and the same centered iid log ratios. Let $P_j=\prod_{k=1}^{j}(-a_k/b_{k-1})$ as in Appendix~A. In one dimension, rounding with mesh $m_j$ permits a shift in the initial thermostat position through the unknown true position in that cell. Let $R_N$ sum the largest cell oscillations of $G_j/P_j$ through $N$, as defined there. This is a radius of possible corrections from those cells, not a finite-record testing error.

\begin{corollary}[Precision and storage]\label{cor:extrema}
Assume the uniform bounds of Appendix~A, including both Lipschitz
bounds. Let drift lengths and forces at each fixed position depend
measurably on the clock. Take $m_j\asymp j^{-s}$, $s\ge0$. With $v=\Var X_0>0$,
\[
 \left(\frac{\log J_N}{2\sqrt{Nv}},\frac{\log R_N}{\sqrt{Nv}}\right)
 \ \Longrightarrow\
 \left(\max_{0\le t\le1} B_t,-\min_{0\le t\le1} B_t\right)
\]
for one standard Brownian motion $B$. Almost surely all polynomially shrinking meshes give equivalent reported laws, even though the exact positions recover the launch velocity at fixed $q_0$. For $m_j=\exp(-c j^\gamma)$ with $c,\gamma>0$, all reported laws are equivalent exactly when $\gamma\le1/2$.
\end{corollary}
\begin{proof}
Bounded increments imply $|P_j|=(b_j/b_0)\exp(S_{j+1}-X_0)\asymp \exp(S_j)$ uniformly in $j$. Bi-Lipschitz bounds give $R_N\asymp\sum_{j=1}^N m_j\exp(-S_j)$. The log sum differs from $-\min_{0\le j\le N} S_j$ by $O(\log(N+1))$ for polynomial meshes. Apply the functional central limit theorem jointly with \eqref{eq:walk}. The series test admits a short independent proof.
Write $Y_n=S_n$ or $-S_n$. For every $b>0$ and $\gamma>1/2$,
Hoeffding's bound gives
$\Pr(Y_n\ge b n^\gamma)\le\exp(-C_b n^{2\gamma-1})$.
Borel--Cantelli with $b=c/2$ therefore gives
$\sum_n\exp(Y_n-cn^\gamma)<\infty$ almost surely.

For the other direction, the event that $Y_n\le a\sqrt n+C$
eventually for some finite $C$ is a tail event. If it had probability
one, $Z_n=\exp(tY_n/\sqrt n)$ would eventually be bounded by
$\exp(t(a+1))$ almost surely for each fixed $t>0$.
The second moments of $Z_n$ are uniformly bounded by Hoeffding's
lemma. Hence $\limsup\mathbb E Z_n\le\exp(t(a+1))$.
But $e^u\ge1+u+u^2/4$ for $|u|\le1$ by squaring
$e^{u/2}\ge1+u/2$. Boundedness and independence give
$\mathbb E Z_n\ge(1+vt^2/(4n))^n$ for large $n$.
Choosing $t$ large gives a contradiction. Kolmogorov's zero-one
law now excludes the upper bound. Intersect over positive integer
$a$ and both signs. This gives divergence for all polynomial meshes
and for $\gamma\le1/2$, as well as divergent exact exposure.
In the convergent case it suffices to intersect over a sequence of
exponents decreasing to $1/2$ at unit coefficient and compare tails.
Apply Theorem~\ref{thm:precision}. At finite positive radius only sufficiently distant projected values are perfectly separable.
\end{proof}

\topic{Exchanging the drift lengths.}
Keep the order of the steps and exchange the drift lengths $a_j$ and $b_j$ at each step.
Write $J_N^\vee$ and $m_s^\vee$ for the zero-displacement precision and
surface magnetization on this exchanged schedule. With the step, inverse Lipschitz
and polynomial mesh bounds of Corollary~\ref{cor:extrema}, every
deterministic schedule with bounded log ratios satisfies
\[
 \left|\log R_N-\tfrac12\log J_N^\vee\right|
 \le A+(s+\tfrac32)\log N
\]
for all sufficiently large $N$, uniformly over schedules with common bounds and a fixed mesh sequence.
Indeed the exchange sends $S_j$ to $-S_j$. Relative to
$-\min_{0\le j\le N}S_j$, the storage log has error at most
$O(1)+(s+1)\log N$ by the preceding sum estimate, and half the
exchanged precision log has error at most $O(1)+\tfrac12\log N$
by \eqref{eq:walk}. Bounded increments control the omitted endpoints.
The exchanged prefactor $r_0^\vee+\alpha$ stays bounded above and away from zero. Thus $\log(R_N m_s^\vee)/\sqrt N\to0$ pathwise.

\subsection{Three controls with two distinct endpoints}
The appendices develop three changes to the experiment, then combine them in Theorem~\ref{thm:joint}. First, a missing frame and a frame read with any independent full-density error give the same null-event classification under the hypotheses of Theorem~\ref{thm:precision-erase}. A bounded cell behaves differently. Its total effect depends on the widths weighted by the inverse drift products. For $r_n=(n/(n+1))^p$, $p\le1/2$, a mesh of order $n^{-s}$ eliminates all perfect pair separation at $s\le 1+p$ under the stated uniform bounds.

Second, in two dimensions let each drift ratio matrix have eigenvalues $1,\rho$ with $0<\rho<1$ and turn by signed angles of magnitude $|\omega|/\sqrt n$. Let the relative signs of successive turns be independent with mean $\lambda$. The effective information exponent is
\[
 p_{\rm rot}=\omega^2(1+\rho\lambda)/(1-\rho\lambda).
\]
Third, replacing the Gaussian kicks with a density having a power singularity, jump or zero changes the threshold $p_*$ for exact recovery. For the family in Appendix~C with exponent $\kappa$ and Gaussian smoothing of order $n^{-q}$, $p_*=\min(2/\kappa,1+(2-\kappa)q)$. For ordinary Gaussian kicks $p_*=1$.

With the uniform geometric assumptions in Appendix~D, the combined criterion for perfect separation of sufficiently distant launches along the surviving direction is
\[
 \boxed{\quad p_{\rm rot}\le p_* \qquad\text{and}\qquad p_{\rm rot}<2(s-1).\quad}
\]
Equality keeps the signal in the first test and destroys it in the second. For Gaussian kicks, $\rho=1/2$, $\omega=1$ and $s=4/3$, consider three schedules with the same eigenvalues, unsigned turns and mesh widths.
\begin{center}
\begin{tabular}{lcll}
\toprule
Turn signs & $p_{\rm rot}$ & Exact positions & Rounded positions\\
\midrule
Persistent & $3$ & equivalent & equivalent\\
Fair after the first & $1$ & one coordinate & equivalent\\
Alternating & $1/3$ & one coordinate & distant pairs separable\\
\bottomrule
\end{tabular}
\end{center}
This example distinguishes recovering a coordinate for all launches from deciding a particular pair. Any positive cell width in the last row leaves sufficiently nearby values with overlapping laws.

\subsection{A molecular coordinate to which the free comparison applies}

\begin{corollary}[A common boost]\label{cor:boost}
Fix a common velocity boost $du$ with known unit vector $u$ for
unconstrained particles of positive masses $m_i$ in independent
isotropic Langevin baths at common positive temperature and friction.
All other launch data are known. The position forces are invariant
under common translations along $u$. Assume measurable global
solutions for the full and transverse baths described below, with
pathwise uniqueness for each full launch. Use the same forces for
BAOAB and exact unwrapped positions. One BAOAB center-of-mass
position strictly dominates the exact molecular phase path from the
same positive lag onward for estimating $d$. Centering all positions
at the center of mass erases the boost in either scheme.
\end{corollary}
\begin{proof}
In normalized friction and noise units put $M=\sum m_i$ and
$a_i=\sqrt{m_i/M}\,u$. In mass-weighted coordinates the projection
along $a$ equals $\sqrt M$ times the center-of-mass component along
$u$. At lag $t$ subtract from it the known projection of
$q_0+t(1+e^{-t})w_0/2$, with $w_0$ the half-kicked velocity before
adding the boost. This leaves the scalar first-position experiment
at launch $\sqrt M d$.

The longitudinal Brownian motion and the transverse bath are
independent by joint Gaussianity. To the unboosted solution driven by
the transverse bath add, along $a$, the free scalar solution from
$(0,\sqrt M d)$ driven by the longitudinal motion. Invariance and
uniqueness identify the sum with the full solution. Thus the delayed
free path simulates the delayed molecular path by drawing the residual
independently. A reverse simulation of the numerical reading would
contradict Theorem~\ref{thm:advantage}. Centering cancels the added
mode, also step by step in BAOAB. No force balance is required.
\end{proof}

\subsection{Interpretation and verification}
Specify the saved step, split times, force convention, coordinates and storage losses. The dynamics use exact arithmetic and ideal randomness. Global Lipschitz assumptions exclude important singular forces. Launch information alone does not assess sampling accuracy.

Lean 4.28.0 covers \href{https://palomar-registry.org/entry.html?id=PALOMAR-2026-12-22-000198\&version=1}{the exact classification} and minimax tests, scalar and coupled force removal and \href{https://palomar-registry.org/entry.html?id=PALOMAR-2026-12-22-000199\&version=1}{two-scale law}, free kinetic comparison and common boost in normalized units. The joint limits in Theorem~\ref{thm:response} and Corollary~\ref{cor:extrema} now follow in Lean from the stated bounded iid hypotheses and the corresponding conditions on the observation schedule. The \href{https://hexagonmath.org/2612.06164}{companion paper} develops the switching law.

Lean covers the storage, erasure and matrix classifications, rotating-axis laws, the product-law test for positive densities, the global Hellinger estimate, vector recovery and both corrected-level decoders. It gives the finite-sample risk bounds and the joint threshold for reported laws, including divergent weighted widths. The bound $(3+\rho)/h$ guarantees invertibility for all schedules when the force Lipschitz constant lies strictly below it. We make no claim of priority or external peer review.

\topic{A direct proof of convergence in law.}
For Theorem~\ref{thm:response} the Lean argument avoids coupling. For a closed set of joint observations, take the closure $K_m$ of all interpolated paths producing such observations at any index $n\ge m$. The sets $K_m$ decrease. A path in their intersection is a locally uniform limit of qualifying paths along indices tending to infinity. At almost every Brownian path the deterministic estimates yield convergence of the observations along every such sequence. Thus the limiting observation belongs to the closed set there. Portmanteau bounds the upper limiting probability by $\Prob(B\in K_m)$ for each $m$. Letting $m\to\infty$ gives the claim by continuity from above. Measurability follows from countably many height evaluations, distances to a dense family in $L^1$ and the individual probes.

\topic{Authorship and data.}
Michael J Reale (Graviterra) directed the research. ChatGPT Astra and collaborating AI agents developed arguments, formalizations, numerical checks, literature comparisons and text. No experimental data were collected.

\topic{How the record law is checked.}
The formal proof builds the measured trajectory from two independent Gaussian innovations per step. The score is reconstructed from the positions. Under launch $d$ its zero-launch version has mean $J_n d$ and variance $J_n$. The likelihood relative to launch zero is the exponential of $d$ times this statistic minus $d^2J_n/2$. This identity gives both the Fisher integral and the optimal two-launch test without a covariance inversion.

If the prefix informations are bounded, the finite likelihood bound on page~\pageref{page:bounded} passes to compact sets by taking decreasing cylinders, then to Borel sets by regularity. The finite likelihoods are conditional expectations of the full likelihood. Their almost sure convergence at unit launch yields the limit score by taking logarithms. Characteristic functions identify its Gaussian law. For unbounded information the formal proof instead constructs a single decoder along a subsequence chosen without the launch.

\topic{From the random walk to the response.}
For bounded centered iid log ratios the functional limit used above
can be proved within the same argument. On a fixed compact time interval,
independent blocks and the scalar central limit theorem give convergence
on each finite grid. A fourth-moment bound controls the oscillation
between grid points. First pass to the limit on the grid, then refine it.
Exhaustion by compact intervals gives the topology of locally uniform
convergence. This step lets one use the same limiting path for the
extrema, response and clock probes.

\topic{Why opposite extrema matter.}
The same walk appears with opposite signs because exact information
sums squared exposures, while saving rounded observations transports
each cell width back through an inverse product. A positive excursion
can make a launch easy to distinguish with exact positions. A negative
excursion can allow a single late cell to hide a large change in the
initial level. The estimates in Corollary~\ref{cor:extrema} apply to
the same realized schedule and all the mesh exponents there. A typical
schedule can exhibit both effects.

\topic{How to read the appendices.}
The following entries locate proofs and individual estimates.
The last two groups concern selected steps. For the precise scope
of each statement see the
\href{https://github.com/graviterra/mathematics/blob/main/preprints/split-langevin/2026-12-22/revision-2/claims.md}{coverage table}.
File suffixes in this table follow \texttt{RingRotorSplit}.
\begin{center}\small
\setlength{\tabcolsep}{5pt}
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}lll@{}}
\toprule
Argument & File suffix & Declaration\\
\midrule
Two unknowns & \texttt{Missing} & \texttt{classification}\\
Mixed storage & \texttt{WidthReporting} & \texttt{reporting}\\
Extrema bounds & \texttt{WidthPhysical} & \texttt{physical}\\
Extrema limit & \texttt{WidthPhysicalJoint} & \texttt{physical\_joint}\\
\midrule
Reported laws & \texttt{StorageCriteria} & \texttt{comparison}\\
Overlap & \texttt{StorageOverlap} & \texttt{singular\_iff}\\
Divergent width & \texttt{StorageUnlimited} & \texttt{unlimited}\\
Polynomial mesh & \texttt{StorageThreshold} & \texttt{polynomial}\\
Lost frames & \texttt{StorageErase} & \texttt{erasures}\\
Readout errors & \texttt{StorageErrors} & \texttt{errors}\\
\midrule
Matrix decoder & \texttt{MatrixDecode} & \texttt{universal\_decoder}\\
Resolvent & \texttt{MatrixGram} & \texttt{resolvent\_limit}\\
Rotating split & \texttt{MatrixRotate} & \texttt{rotating}\\
Common boost & \texttt{BoostMolecule} & \texttt{molecule}\\
Random signs & \texttt{MatrixPersistence} & \texttt{persistence}\\
\midrule
Product laws & \texttt{AffinityDichotomy} & \texttt{dichotomy}\\
Vector recovery & \texttt{DirectionCusp} & \texttt{recovery}\\
\midrule
Reported kicks & \texttt{MatrixPhysical} & \texttt{physical}\\
Gaussian level & \texttt{MatrixOutput} & \texttt{gaussian}\\
Power density & \texttt{MatrixRecover} & \texttt{cusp}\\
Joint series & \texttt{PowerJoint} & \texttt{joint\_criterion}\\
\bottomrule
\end{tabular}
\end{center}
\clearpage
\topic{Guide to the formal statements.}
Each file name starts with \texttt{RingRotor}. The namespace prefix is \texttt{TetraStereo.Engine.RingSaddle}. The \href{https://github.com/graviterra/stereolib/blob/dab666ec95b00dbdd55bcba25b12d653c40e3d36/TetraStereo/Engine/RingRotorSplitJointVelocityAudit.lean}{joint audit} checks dependencies of every local theorem, including private and generated declarations. For the unknown launch see \texttt{Missing.OU.classification} in \texttt{SplitMissing}.
\begin{center}\small
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.06}
\begin{tabular}{@{}lll@{}}
\toprule
Argument & File suffix & Declaration\\
\midrule
\multicolumn{3}{@{}l}{\textit{Exact records}\quad\texttt{Split.Schedule}}\\
Reconstruct the kicks & \texttt{Split} & \texttt{replay}, \texttt{recover}\\
Compare laws & \texttt{SplitLaw} & \texttt{dichotomy}\\
Retained coordinates & \texttt{Exposure} & \texttt{classification}\\
One decoder & \texttt{SplitDecode} & \texttt{universal\_decoder}\\
Measurable questions & \texttt{SplitExact} & \texttt{recoverable\_iff}\\
Random launches & \texttt{SplitPopulation} & \texttt{ensemble}\\
Finite test & \texttt{SplitLaunchNewFinite} & \texttt{exact\_position\_error}\\
Full minimax risk & \texttt{SplitLaunchNewSwap} & \texttt{exact\_record\_minimax}\\
Two frames & \texttt{SplitLaunchNewPopulation} & \texttt{two\_frame\_identification}\\
Fixed split & \texttt{SplitTiming} & \texttt{fixed\_timing}\\
Power schedule & \texttt{SplitBoundary} & \texttt{power\_timing}\\
\midrule
\multicolumn{3}{@{}l}{\textit{Delayed free experiment}\quad\texttt{Sampled}}\\
Explicit Gaussian kernel & \texttt{SampledOU} & \texttt{free\_sameNull}\\
Position cost limit & \texttt{SampledPrecision} & \texttt{velocityInfo\_limit}\\
Strict inequality & \texttt{SplitAdvantage} & \texttt{phase\_lt\_one\_position}\\
Markov continuation & \texttt{SplitDelay} & \texttt{strict\_future}\\
\midrule
\multicolumn{3}{@{}l}{\textit{Independent displacement}\quad\texttt{Bridge}}\\
One-step cost & \texttt{SplitBridge} & \texttt{step\_minimum}\\
Finite minimum & \texttt{SplitCost} & \texttt{matching\_minimum}\\
Finite comparison & \texttt{SplitBridge} & \texttt{sandwich}\\
\multicolumn{3}{@{}l}{\textit{Exit problem}\quad\texttt{SplitTime}}\\
Clipped walk & \texttt{SplitTimeExit} & \texttt{log\_exit}\\
\multicolumn{3}{@{}l}{\textit{Scalar position laws}\quad\texttt{Launch.Scheme}}\\
Physical likelihood & \texttt{SplitForced} & \texttt{forced}\\
Recovery criterion & \texttt{SplitClassification} & \texttt{recover\_iff}\\
Full record & \texttt{SplitStream} & \texttt{infinite}\\
Joint critical window & \texttt{SplitTransition} & \texttt{crossover}\\
Random exponent & \texttt{SplitTransition} & \texttt{transition}\\
\multicolumn{3}{@{}l}{\textit{Two resolutions}\quad\texttt{SplitExit}}\\
Stopped sums & \texttt{SplitExitMeet} & \texttt{Clock.intersection}\\
Joint survival & \texttt{SplitExitMixture} & \texttt{two\_scale\_exponents}\\
\multicolumn{3}{@{}l}{\textit{Molecular response}\quad\texttt{Response}, \texttt{Wiener.Process}}\\
Slope error & \texttt{SplitResponseTransfer} & \texttt{error\_bound}\\
Coupled limit & \texttt{SplitResponseJoint} & \texttt{joint\_response}\\
Joint weak law & \texttt{SplitResponseProcess} & \texttt{response\_law}\\
\bottomrule
\end{tabular}
\end{center}

\clearpage
\appendix
\phantomsection\label{supp}\pdfbookmark[1]{Mathematical supplement}{supplement}
\rhead{\small\sffamily\color{ink}MATHEMATICAL SUPPLEMENT}
{\Large\bfseries\color{ink}Mathematical supplement}\par
Each appendix defines its own notation. In particular $A,B$ are kick fields in Appendix~A and drift matrices in Appendix~B. The schedules are known. Random schedules are revealed independently of the bath.
\section{A second threshold for the precision of saved positions}
\label{sec:precision}

At the critical drift schedule the exact trajectory still identifies
the initial thermostat position. Even a grid whose spacing decreases as
$j^{-3/2}$ can remove that distinction. We give the sharp boundary for a
class of coupled nonlinear forces. The result compares null events of
infinite records from two fixed launches. Equivalence still permits large
differences in probabilities.

\subsection{Model and result}
Let the initial phase be $(q_0,v_0)\in\mathbb R^{2d}$, $d\ge1$. At
steps $n=0,1,\ldots$ use known Borel velocity kicks $B_n,A_n$ and
independent standard Gaussian vectors $\xi_n$ in $\mathbb R^d$. Write
\begin{align*}
w_n&=v_n+B_n(q_n), & z_n&=q_n+a_nw_n,\\
v_n^+&=\alpha_nw_n+\sigma_n\xi_n, &
q_{n+1}&=z_n+b_nv_n^+,\qquad v_{n+1}=v_n^++A_n(q_{n+1}).
\end{align*}
The schedule is deterministic. The scalars $a_n,b_n,\sigma_n$ lie in a
compact subinterval of $(0,\infty)$ and $0\le\alpha_n\le1$. The first
saved position is $q_1$. Define
\begin{align*}
G_j(x)&=(1+a_j/b_{j-1})x+a_j\bigl(A_{j-1}(x)+B_j(x)\bigr),\\
P_0&=1,\qquad P_j=\prod_{k=1}^j(-a_k/b_{k-1}),\qquad j\ge1.
\end{align*}
Assume every $G_j$ is a homeomorphism onto $\mathbb R^d$ and that a
single constant $L$ bounds the Lipschitz constants of all $G_j$ and
$G_j^{-1}$. For example, it suffices that
\[
\inf_j\bigl(1+a_j/b_{j-1}-a_j\operatorname{Lip}(A_{j-1}+B_j)\bigr)>0.
\]
The reverse triangle inequality gives the lower bound and contraction
solves $G_j(x)=y$. Such a hypothesis needs separate justification for a
molecular force field. It excludes an uncancelled singular repulsive core in the combined kick.

At each $j\ge1$ use one of two prescribed observation rules. Round to a
nearest Cartesian grid point with mesh $\delta_j$, or add an independent
uniform error in $[-\delta_j/2,\delta_j/2]^d$. The errors are independent
across steps and independent of the bath. The bounded widths
$\delta_j\ge0$, the grid origins and the choice of rule are fixed in
advance. At zero width save the exact value. For a reported value $r$
let $Q_j(r)=r+(-\delta_j/2,\delta_j/2)^d$ at positive width and
$Q_j(r)=\{r\}$ otherwise. The possible centers $r$ range over the given
grid for rounding and over all of $\mathbb R^d$ otherwise. Boundaries of
positive-width cells have probability zero.

For sets $S,T$, write $S-T=\{x-y:x\in S,\ y\in T\}$ and use the
corresponding convention for sums. Set
\begin{align*}
H&=\sum_{j\ge1}\frac{\delta_j}{|P_j|},&
D_j&=\bigcup_r \frac{G_j(Q_j(r))-G_j(Q_j(r))}{P_j},&
D&=\bigcup_{m\ge1}(D_1+\cdots+D_m).
\end{align*}
Thus $D_j=\{0\}$ at exact frames. Positive-width frames allow a
neighborhood of zero. The set $D$ retains the geometry of the force
inside individual cells.

\begin{theorem}\label{thm:precision}
Suppose $\sum_{n\ge1}|P_n|^2=\infty$, the regime in which the full
exact record recovers $z_0$. Put $\Delta=z_0'-z_0$ for the two launches.
The reported records have equivalent laws if $\Delta=0$ or $H=\infty$.
For $\Delta\ne0$ and $H<\infty$ neither law is absolutely continuous
with respect to the other. In that case they are mutually singular
exactly when $\Delta\notin D$.

If $\sum_{n\ge1}|P_n|^2<\infty$, all reported laws are equivalent.
\end{theorem}

\begin{corollary}\label{cor:precision-clock}
Suppose $a_n/b_n=(n/(n+1))^p$ for $n\ge1$ and
$\delta_j\asymp j^{-s}$ with $s\ge0$. For $p>1/2$ even the exact laws
are equivalent. For $p\le1/2$ the exact record recovers $z_0$, yet the
reported laws are equivalent for all launches exactly when $s\le1+p$.
For $s>1+p$ in this visible regime, nearby distinct pre-thermostat positions have
overlapping incomparable laws and sufficiently separated ones have
mutually singular laws.
\end{corollary}
\begin{proof}
Telescoping gives $|P_n|=(b_n/b_0)(n+1)^{-p}$. Apply the two series
tests. For finite $H$ the set $D$ lies in a ball of radius
$L\sqrt d\,H$ and contains a ball of positive radius since some width
is positive.
\end{proof}

In dimension one put
\[
R=\sum_{j:\delta_j>0}\frac{\sup_r\operatorname{osc}_{Q_j(r)}G_j}{|P_j|},
\]
where oscillation is the supremum minus the infimum.
A positive-width cell has an open interval as its image. The union
of its difference intervals over reports is centered at zero, with
radius given by the corresponding summand. Taking finite sums and
then their increasing union gives $D=(-R,R)$ for $R>0$.
In the visible regime even $|\Delta|=R$ gives singularity for
$0<R<\infty$. If $R=0$ then $D=\{0\}$.
For example, with constant full step $h$, equal half drifts and
$A_n(x)=B_n(x)=-h\omega^2x/2$, one has
$R=2|1-h^2\omega^2/4|\sum_j\delta_j$ when $|h\omega|\ne2$.
At resonance the homeomorphism hypothesis fails.

\subsection{Exact observations and restart}
Define $\lambda_n=b_n\alpha_n/a_n$, $\tau_n=b_n\sigma_n$,
$\beta_n=(1+\lambda_n)P_n$, and
$C_n(q)=\sum_{j=1}^nG_j(q_j)/P_j$. Direct elimination gives
\[
z_n/P_n=z_0+C_n(q),\qquad
q_{n+1}=(1+\lambda_n)z_n-\lambda_n q_n+\tau_n\xi_n.
\]
In particular, for $n\ge1$,
\begin{equation}\label{eq:precision-y}
Y_n(q)=\frac{q_{n+1}+\lambda_nq_n}{\beta_n}-C_n(q)
=z_0+\frac{\tau_n}{\beta_n}\xi_n.
\end{equation}
The change from the positions to $q_1,Y_1,Y_2,\ldots$ is triangular
and bimeasurable. The variables on the right are independent of $q_1$.
Although $P_n$ uses drifts from adjacent steps, the coefficient
\[
\frac{\beta_n}{\tau_n}
=-\frac{a_n/b_n+\alpha_n}{b_0\sigma_n}
  \prod_{k=1}^{n-1}(-a_k/b_k)
\]
uses the drift ratios within steps. Under our compact bounds,
$|\beta_n/\tau_n|\asymp |P_n|$.

Write $J_N=\sum_{n=1}^N(\beta_n/\tau_n)^2$. If $J_N$ diverges,
average the $Y_n$ with weights $(\beta_n/\tau_n)^2$ through a
deterministic subsequence of horizons with $J_N\ge k^2$ at its
$k$th term. Coordinate variances are $1/J_N$, so Chebyshev's
inequality and Borel--Cantelli give almost sure recovery of $z_0$.
If $J_\infty$ is finite, the Gaussian shifts are square summable and
all exact laws are equivalent by the Gaussian product criterion. At
equal midpoints only the first draw differs and its density is positive.
Common reporting channels preserve equivalence.

Restarting after any finite prefix of length $m$ divides subsequent
coefficients by the nonzero constant $P_m$ and removes finitely many
terms. The new record starts at $q_{m+1}$. The statements above apply
to $z_m$, including for a random phase independent of the future bath.
In particular the null events of the remaining reports depend only on
$z_m$. A measurable reference kernel for any such midpoint is obtained
by starting at $q_m=z_m$ with velocity $-B_m(z_m)$ and applying the
same reporting rules to the future.

\subsection{Proof of Theorem~\ref{thm:precision}}
\begin{proof}
It remains to treat distinct midpoints when $J_N$ diverges.
Consider a prefix through $m$ containing a positive width. The joint
law of the reports $r_1,\ldots,r_m$ and $t=z_m/P_m$ has the same
null events as product reference measure restricted to
\begin{equation}\label{eq:precision-open}
t\in z_0+\sum_{j\le m}G_j(Q_j(r_j))/P_j.
\end{equation}
Use counting measure on grids and Lebesgue measure for the other
reports and for $t$. Indeed, sequential nonsingular Gaussian densities
give every true finite position prefix a strictly positive density.
After fixing the reports, the positive-width positions have the
Lebesgue class in the product of the open cells. Bi-Lipschitz changes
preserve that class. Summation gives the volume class on the open sum
of their images. This follows by integrating the nonempty open sections
after an invertible linear change. The exact terms translate this sum.
All sets in \eqref{eq:precision-open} are measurable jointly in the
reports and $t$. For example, vary all but one of the positive-width
inputs over a countable dense set in their cells and solve for the last
by its continuous inverse. Openness of the cells makes this test exact.
The conditional suffix law is equivalent to the common reference
kernel at $P_m t$ by the restart argument. This replacement preserves
null events by integration.

If $\Delta\in D$, some finite choice of cells makes the two sets in
\eqref{eq:precision-open} overlap. Their intersection is open in $t$.
For uniform errors the chosen true positions remain interior when the
centers vary in a neighborhood. Exact reports translate both sets
equally. The overlap therefore has positive reference measure.
Extending by the common suffix kernel and then dropping $t$ preserves
overlap of the two laws.

\medskip\noindent\emph{Divergent $H$.}
Put $s_j=\delta_j/|P_j|$. Let $I_j$ indicate that a positive-width
position lies in the middle half of its cell in every coordinate.
Conditional on bath draws through $\xi_{j-2}$ and readout errors through frame $j-1$, the probability of this event at a
positive width is at least $c>0$ uniformly in $j$. For uniform errors
it is $2^{-d}$. For grids, take a box centered at the conditional
Gaussian mean with fixed side exceeding four times the maximum mesh
bound. Complete cells in this box have total volume bounded below and
the Gaussian density has a uniform positive lower bound there. Use the
middle fraction $2^{-d}$ of their volume.

Iterated conditioning gives
\[
\mathbb E\exp\left(-\sum_{j\le m}s_j I_j\right)
\le\prod_{j\le m}\bigl(1-c(1-e^{-s_j})\bigr).
\]
The product tends to zero for divergent $H$, so
$\sum_j s_j I_j=\infty$ almost surely. At each such interior position,
varying $q_j$ inside the same cell changes $G_j(q_j)/P_j$ by any
vector of norm less than $s_j/(4L)$. The balls add. At some finite
$m$ the actual $t$ for the first launch thus also belongs to the open
set for the second launch at the same reports. On this overlap the
joint laws have the same null events, including after adjoining the
remaining reports. A null event of the second report law therefore
has zero probability under the first law on each of these finite
overlaps. Their countable union has full probability under the first
launch. Interchanging launches proves equivalence.

\medskip\noindent\emph{Finite $H$.}
Compute the same subsequential weighted limit from $Y_n(r)$ as in
\eqref{eq:precision-y}, using zero if the limit fails. Almost surely
the resulting observable satisfies
\begin{equation}\label{eq:precision-t}
T(r)=z_0+\sum_j\frac{G_j(q_j)-G_j(r_j)}{P_j}.
\end{equation}
The series has deterministic absolute tail bound
$L\sqrt d\sum_{j>m}s_j/2$. The direct errors in the first fraction in
\eqref{eq:precision-y} are bounded by a constant times
$s_n+s_{n+1}$ because $|P_{n+1}/P_n|$ is bounded. They tend to zero.
Weighted averages preserve convergence since the positive weights
have divergent sum.

Choose a signed coordinate where the two initial levels satisfy
$a>b$ and suppose the first report law is absolutely continuous
with respect to the second. Truncate the correction with tail at
most $\eta<(a-b)/2$. The two truncated corrections $U,V$ in this
coordinate are bounded with equivalent laws by positive prefix
densities and the common reporting mechanism. If $V\le M$ almost
surely, the signed coordinate of $T$ is at most $b+M+\eta$ under
both launches. Hence $a+U-\eta\le b+M+\eta$ and the improved
bound $M-(a-b-2\eta)$ transfers from $U$ to $V$. Iteration
contradicts the lower bound. Reversing the signed coordinate
excludes the other direction of absolute continuity.

For singularity, restrict both inputs to Borel sets of full measure
where \eqref{eq:precision-t} and cell membership hold. One report in
both images would give $\Delta=\sum_j(G_j(q_j)-G_j(q'_j))/P_j$.
If $\Delta\ne0$, a nonzero summand is interior to its row difference
set. It can absorb the entire tail after a sufficiently large
truncation. Thus $\Delta\in D$. Outside $D$ the images are disjoint
analytic sets, so Lusin separation gives a Borel separating event.
The finite overlap argument proves the converse.
\end{proof}

\newpage
\subsection{A finite number of lost frames}
Use positive drifts, Borel kicks, nonnegative diagonal damping and positive
diagonal noise. With coordinatewise coefficients let $\Pi$ keep the axes with
$\sum_{n\ge1}(\beta_{i,n}/\tau_{i,n})^2=\infty$.

\begin{theorem}\label{thm:precision-erase}
Erase a finite set $E$ of post-launch positions. For arbitrary launch
distributions independent of the bath, absolute continuity in either direction
and mutual singularity of the remaining records are exactly those of
the laws of
\[
U=\Pi z_0+\sum_{j\in E}\Pi G_j(X_j)/P_j
\]
with independent standard normal vectors $X_j$ independent of the
launch. Additive readout errors on those frames give the same classification
if their joint law is independent of the record and has a density
positive almost everywhere. Errors at different frames may be dependent.
\end{theorem}
\begin{proof}
Choose $m>\max(E\cup\{0\})$. Replace the first $m$ bath rows by the
realized positions $q_1,\ldots,q_m$, leaving all later innovations
unchanged. This preserves the product null sets conditional on any
launch. Indeed, replacing rows in reverse time order makes each
replacement a translation and nonsingular diagonal rescaling of
an independent Gaussian row given the preceding rows. The inverse
recovers the kicks successively. Thus for null events we can prescribe
the first $m$ positions by independent standard normals, independent
also of the launch and future bath.

Fill the missing frames with zero. At the same time change the
initial pre-thermostat position to
\[
 z_0^*=z_0+\sum_{j\in E}\frac{G_j(q_j)-G_j(0)}{P_j}.
\]
The identity for $z_m/P_m$ shows that this leaves $z_m$ unchanged.
Since $q_m$ is retained, every later position is unchanged with the
same future kicks. The corrected level $\Pi z_0^*$ is $U$ minus a
known constant. The remaining prescribed prefix and future bath are
independent of this level.

On this experiment a common decoder reads $\Pi z_0^*$ by using only
innovations after the prescribed prefix in the exact-record decoder.
Conversely the suffix can be replayed at any change of the invisible
coordinates of $z_0^*$ by the same square-summable Gaussian translation
as for exact records, restricted to the future rows. Thus the null
events conditional on the original launch and omitted draws depend
only on $U$. The common decoder and this conditional comparison give
both equivalences after integration over the launch and omitted draws.

Finally a joint additive error independent of the clean record with
positive density almost everywhere on the affected frames remains in
the same measure class after every translation. Conditional on the
clean record one can therefore replace the corrupted entries by an
independent draw from a fixed such density. Discarding or appending
that draw preserves both comparisons.
\end{proof}

One erased bi-Lipschitz onto $G_j$ suffices for equivalence across
all launches. Its projected term has the Lebesgue class, which survives
addition of independent terms. Further losses preserve equivalence.
Even a tiny Gaussian error on one frame can thus change the null sets.
There is no uniform testing bound as that error vanishes.

For BAOAB, $G(x)=2x+(h^2/2)F(x)$, so $h^2\operatorname{Lip}(F)<4$
suffices. Every proper subset of the frames then gives equivalent laws
by projection, including any stride of two or more. At the harmonic
boundary $F(x)=-4x/h^2$ one has $G=0$ and every finite erasure leaves
the original projected level intact.

\clearpage
\section{The direction of a timing error matters}
\label{sec:rotating}

Two schedules can have the same drift eigenvalues at every step
and turn their axes through the same unsigned angles, yet reveal
different amounts of the launch. In the example below one schedule
makes all record laws equivalent. The other allows exact recovery
of one real coordinate. We first construct a decoder for general
matrix drifts. We then follow a vector close to the slowly turning
axis. Its lag behind that axis determines the loss of information,
and area contraction shows why a single vector suffices.

\subsection{Matrix drifts and a decoder}

In $\mathbb R^d$ take the update
\begin{align*}
 w_n&=v_n+f_n(q_n), & t_{n+1}&=D_n w_n+\Sigma_n\xi_n,\\
 q_{n+1}&=q_n+A_n w_n+B_n t_{n+1},&
 v_{n+1}&=t_{n+1}+g_n(q_{n+1}).
\end{align*}
All matrices and Borel kick fields are known and fixed in advance,
$B_n$ and $\Sigma_n$ are invertible, and the $\xi_n$ are independent
standard Gaussian vectors. We observe $q_1,q_2,\ldots$ in full.
Write
\[
 u=B_0^{-1}(q_0+A_0w_0),\qquad
 R_n=B_n^{-1}A_n,\quad P_0=I,\quad P_n=R_nP_{n-1}\quad(n\ge1).
\]
Define the matrices and subspace
\[
 T_n=\Sigma_n^{-1}(D_n+R_n)P_{n-1},\quad
 H_N=\sum_{n=1}^N T_n^\top T_n,\quad
 K=\{a:\sup_N a^\top H_Na<\infty\}.
\]
Let $\Pi$ be the orthogonal projection onto $K^\perp$.

\begin{theorem}[Observable subspace]\label{thm:matrix-visibility}
Two record laws are equivalent exactly when their values of $\Pi u$
agree. Otherwise they are mutually singular. One Borel decoder recovers
$\Pi u$ on a common event of bath probability one for every launch.
A measurable launch question can be recovered almost surely for
every launch exactly when it is constant on the fibres of $\Pi u$.
The limit $C=\lim_N(I+H_N)^{-1}$ exists and has range $K$.
\end{theorem}

\begin{proof}
Reconstruct the noise from the observed positions using the reference
launch $q_0=w_0=0$. Given a current state and the next position, solve
first for $t_{n+1}$ and then for $\xi_n$. These operations are Borel,
and replay inverts them. Denote the reconstructed noise by
$\widehat\xi_n$. The true minus reference gap in $w_1$ is $-u$.
Thereafter the kicks cancel at matched positions, so the gap in
$w_n$ is $(-1)^nP_{n-1}u$ for $n\ge1$. Thus a Borel bijection sends
the observations to
\begin{align*}
 \widehat\xi_0&=\xi_0+\Sigma_0^{-1}(D_0w_0+u),\\
 Y_n&=(-1)^n\widehat\xi_n=T_nu+\epsilon_n,\qquad
 \epsilon_n=(-1)^n\xi_n\quad(n\ge1).
\end{align*}
The first vector contributes finite translation energy. The Gaussian
shift criterion gives the asserted comparison of laws.

Index the scalar rows of $T_n$ by $i=(j,n)$, and write $t_i$
for the corresponding vector in the launch space. For a finite set
$F$ of rows define
\[
 B_F(x,y)=\langle x,y\rangle+
       \sum_{i\in F}\langle t_i,x\rangle\langle t_i,y\rangle,
 \qquad B_F(C_Fv,y)=\langle v,y\rangle.
\]
The positive definite form gives a unique $C_F$, equal to
$(I+H_N)^{-1}$ on the first $N$ complete blocks. For $F\subseteq G$,
expanding $B_F$ and using $B_F\le B_G$ on the diagonal gives
\[
 \|C_Gv-C_Fv\|^2
 \le B_F(C_Gv-C_Fv,C_Gv-C_Fv)
 \le \langle v,C_Fv\rangle-\langle v,C_Gv\rangle .
\]
The last two scalar terms are nonnegative and decrease as rows
are added. Thus $C_Fv$ converges, independently of the exhaustion,
to a self-adjoint linear map applied to $v$, denoted by $Cv$.

Fix $F$. The bound $B_F(C_Gv,C_Gv)\le\langle v,C_Gv\rangle$
passes to the limit, so $Cv\in K$. Conversely take $u\in K$
and $v$ orthogonal to the range of $C$, hence $Cv=0$.
Expand $B_F(u-aC_Fv,u-aC_Fv)\ge0$ and pass to the limit to get
\[
  2a\langle v,u\rangle
  \le \|u\|^2+\sum_i\langle t_i,u\rangle^2,\qquad a\in\mathbb R .
\]
This forces $\langle v,u\rangle=0$. The range is closed in finite
dimension, proving the assertion.

For each member $v$ of an orthonormal basis of $K^\perp$ use
$\sum_{i\in F}\langle t_i,C_Fv\rangle Y_i$ on successive complete
blocks, with $Y_i$ denoting a scalar reading. Its deterministic part
is $\langle v-C_Fv,u\rangle$. Its noise variance is at most
$\langle v,C_Fv\rangle\to0$. Choose a deterministic subsequence
for each basis member with summable variances. Chebyshev's inequality
and Borel--Cantelli give convergence of the noise to zero on a common
event independent of $u$. Take the coordinate limits where they exist
and use zero elsewhere. The resulting Borel decoder recovers $\Pi u$.
Equivalent laws force any
recoverable question to be constant on each fibre. A Borel section for
$y\in K^\perp$ is $q_0=B_0y,\ v_0=-f_0(q_0)$, proving sufficiency.
\end{proof}

\subsection{A rotating split with constant eigenvalues}

In the plane let $0<\rho<1$ and let $R_n$ have eigenvalues $1,\rho$
in the orthonormal frame at angle $\phi_n$ for $n\ge1$.
Take $D_n=\alpha I$, $\Sigma_n=\sigma I$ with
$0<\alpha<1$, $\sigma>0$. A fixed total drift $hI$, $h>0$, is
realized by the positive definite matrices
\[
 B_n=h(I+R_n)^{-1},\qquad A_n=hI-B_n\quad(n\ge1),\qquad
 A_0=B_0=(h/2)I .
\]
The force fields may couple the two coordinates. One direction uses
the midpoint, the other a contracting split. This is a directional
modification of the integrator. In general successive $R_n$ do not
commute.

Let $\delta_n=\phi_{n+1}-\phi_n$. For $N\ge1$ set
\[
 E_N=\sum_{j,k=1}^{N}\rho^{|j-k|}\delta_j\delta_k,\qquad E_0=0.
\]

\begin{theorem}[Rotating axes]\label{thm:rotating}
Suppose $\sum_n|\delta_n|^4<\infty$. Exactly one independent linear
coordinate of $u$ survives if $\sum_{N\ge0}\exp(-E_N)=\infty$.
Otherwise all record laws are equivalent. In the first case
$H_N/\sum_{j=0}^{N-1}\exp(-E_j)$ converges to a nonzero rank-one
matrix whose range is the observable line.
\end{theorem}

\begin{proof}
Choose $0<q<1$ with $q^3>\rho$, and $0<d<1$ with
$\rho+d\le(1-d)q$. We use the same bound for the linear and nonlinear lags. Put
\[
 g_1=1,\qquad g_{n+1}=\max\{qg_n,|\delta_n|/d\},\qquad
 b_1=0,\qquad b_{n+1}=\delta_n+\rho b_n.
\]
Then $\sum g_n^4<\infty$ by summing
$g_{n+1}^4\le q^4g_n^4+|\delta_n|^4/d^4$.
Moreover $|\delta_n|+(\rho+d)g_n\le g_{n+1}$, so
$|b_n|\le g_n$.

Take $m$ large enough that $g_n\le1/2$ and $g_n^2\le d$ for
$n\ge m+1$. Choose $a$ so that $z_m=P_ma$ is the unit first
axis at step $m+1$. Each factor is invertible. Starting with
$\beta_{m+1}=0$, let $\beta_n$ be the signed angle from
$z_{n-1}=P_{n-1}a$ to the first axis at step $n$. Resolving along
the two axes gives
\begin{align*}
 F(x)&=\arctan(\rho\tan x),\qquad
 \beta_{n+1}=\delta_n+F(\beta_n),\\
 \|z_n\|^2/\|z_{n-1}\|^2&=1-(1-\rho^2)\sin^2\beta_n.
\end{align*}
For $|x|\le1/2$, $|F(x)-\rho x|\le|x|^3$.
Indeed $0\le F(x)\le x$ for $x\ge0$ in this interval.
Apply $y\le\tan y\le y+y^3$ to both $x$ and $F(x)$ and use
oddness. Induction gives $|\beta_n|\le g_n$ on the tail. Also
$|\beta_n-b_n|\le Dg_n^3$ for some $D$. Choose $D$ to cover the
initial discrepancy and satisfy $D(q^3-\rho)\ge1$. Each step
then costs at most $(1+\rho D)g_n^3\le Dg_{n+1}^3$.

Taking logarithms of the norm ratios now costs a summable error.
Indeed the error from replacing $\beta_n^2$ by $b_n^2$ is bounded
by $2Dg_n^4$ and the logarithmic expansion has remainder
$O(g_n^4)$. Expanding the linear recursion gives
\[
 E_N=(1-\rho^2)\sum_{n=1}^N b_n^2+b_{N+1}^2.
\]
Since $b_n\to0$, $\log\|z_N\|^2+E_N$ tends to a finite limit.
Thus $\|z_N\|^2\sim c\exp(-E_N)$ for some $c>0$.

In fact the last stage only needs
$\|z_n\|^2/\|z_{n+1}\|^2\to1$. Put
$d_n=\rho^n/\|z_n\|^2$. Since $d_{n+1}/d_n\to\rho$,
$d_n=O(r^n)$ for every $\rho<r<1$.
Write $P_nv=\ell_n(v)z_n+r_n(v)$ with $r_n(v)\perp z_n$.
Area contraction and orthogonal projection give
\[
 \|z_n\|\,\|r_n(v)\|=\rho^n|\det(a,v)|,\qquad
 |\ell_{n+1}(v)-\ell_n(v)|\le
 \frac{d_{n+1}}{\rho}|\det(a,v)|.
\]
Since $\|z_n\|\le\|a\|$, both errors decay geometrically.
Thus $\ell_n\to\ell$, $\ell(a)=1$, and on $\ker\ell$ both
$P_n v$ and $T_{n+1}v$ decay geometrically. For the reference
trajectory we have the exact identity
\begin{align*}
 (1+\rho)\sigma^2 \|T_{n+1}a\|^2
 &= \big((1+\rho)\alpha^2+2\rho\alpha\big)\|z_n\|^2\\
 &\quad+(1+\rho+2\alpha)\|z_{n+1}\|^2 .
\end{align*}
Indeed $(1+\rho)R_{n+1}=R_{n+1}^2+\rho I$. It follows that
$\|T_{n+1}a\|^2\sim c(1+\alpha)^2\exp(-E_n)/\sigma^2$.
If the scalar series converges all shifts have finite energy. If it
diverges the finite-energy subspace is $\ker\ell$. In this case
sum the reference asymptotic and decompose any vector into
$\ell(v)a$ and a vector in $\ker\ell$. Cauchy--Schwarz makes the
mixed terms negligible after division by the diverging sum. This
gives the stated rank-one limit and Theorem~\ref{thm:matrix-visibility}
gives the recovery criterion.
\end{proof}

\newpage
\subsection{A sharp dependence on the signs of the turns}

Let $\delta_n=\omega s_n/\sqrt n$ with $s_n\in\{-1,1\}$.
To interpolate between persistent and alternating turns, fix $s_1$,
draw independent signs $r_n$ with common mean $\lambda$ for $n\ge2$,
and set $s_n=r_ns_{n-1}$. Reveal the schedule before sampling the
independent bath. All claims below are conditional on that known
schedule.

\begin{theorem}[Persistence threshold]\label{thm:persistence}
For almost every such schedule, one coordinate is recoverable exactly
when
\[
 p=\omega^2\,\frac{1+\rho\lambda}{1-\rho\lambda}\le1.
\]
The largest eigenvalue of $H_N$ grows as a positive constant times
$N^{1-p}$ for $p<1$ and as a positive constant times $\log N$ for
$p=1$. For $p>1$ it stays bounded.
\end{theorem}
\begin{proof}
Use $h_n=\omega/\sqrt n$ and put $M_n=s_nb_n$ with $b_n$ as
in the preceding proof. The resulting recurrence and energy are exact.
\[
 M_1=0,\quad M_{n+1}=r_{n+1}(h_n+\rho M_n),\qquad
 E_N=\sum_{n=1}^N(h_n^2+2\rho h_nM_n).
\]
Set $U_n=h_n(h_n+\rho M_n)(r_{n+1}-\lambda)$. Then
\[
 (1-\rho\lambda)E_N=(1+\rho\lambda)\sum_{n=1}^N h_n^2
 +2\rho\sum_{n=1}^N\bigl(U_n-h_n(M_{n+1}-M_n)\bigr).
\]
The $U_n$ are martingale differences. The deterministic envelope
from the previous proof depends only on the absolute turns, and
$|M_n|\le g_n$. Hence $|h_n|+\rho|M_n|\le g_{n+1}$ and
$|U_n|\le2g_{n+1}^2$. The partial sums of $U_n$ are bounded in
$L^2$ since $\sum g_n^4<\infty$, so they converge almost surely.
The sum of the terms involving the increments of $M_n$ converges by summation by parts since $h_n$ has finite
variation and $M_n\to0$. The harmonic series formula now gives
$E_N-p\log N\to C$ almost surely for a finite random $C$.

Thus $\exp(-E_n)\sim e^{-C}n^{-p}$. The previous theorem gives
the recovery threshold. In the divergent cases the normalized largest
eigenvalue lies between the normalized Rayleigh quotient in the visible
direction and the normalized trace. Both converge to the same positive
number by the rank-one limit. The usual power-sum equivalents give
the stated growth. In the convergent case finite energy in each
coordinate bounds the trace and hence the largest eigenvalue.
\end{proof}

For $\rho=1/2$ and $\omega=1$, persistent turns give $p=3$,
fair independent turns after the first give $p=1$, and alternating turns give
$p=1/3$. These schedules have identical drift spectra and identical
unsigned changes of axis at each step. The correlation between turns
determines whether the data accumulate finite, logarithmic or
polynomial information about the most visible direction.

\clearpage
\section{How smoothing a non-Gaussian kick moves the transition}
\label{sec:kick-smoothing}

Does the half-power threshold depend on the bath? We change the law of
the random velocity kick while retaining the split update and exact position
observations. This is a sensitivity analysis of a numerical scheme.
These altered kicks need not preserve a Maxwellian velocity law.

Consider independent scalar observations
\begin{equation}\label{eq:kick-model}
 Y_j=b_j^\top\theta+X_j+s_j G_j,\qquad j\ge 1 .
\end{equation}
Here $\theta\in\mathbf R^d$ is unknown, the known rows $b_j^\top$ are
uniformly bounded, $0\le s_j\le 1$, and all $X_j,G_j$ are independent.
The $G_j$ are standard normal. Fix $0<\kappa<2$. The $X_j$ have common density
\[
 f(x)=C\,\lambda_\pm^{(\kappa+1)/2}
       |x|^{\kappa-1} \exp(-\lambda_\pm x^2),\qquad
 \pm x>0 ,
\]
with normalizing constant $C$ and positive $\lambda_+,\lambda_-$.
Require $\lambda_+\ne\lambda_-$ when $\kappa=1$. The two half-line first
moments cancel by scaling. The density has a pole for $\kappa<1$, a jump for
$\kappa=1$ and a zero for $\kappa>1$. It is positive almost everywhere.
The variance is finite. If the kick is divided by its standard deviation,
multiply that observation by the same standard deviation to return to
\eqref{eq:kick-model}. The row is rescaled by a factor bounded above and
away from zero.

For the split dynamics one can read the kicks back from positions using a
fixed reference launch. The displacement of this reconstructed kick from
the actual one is deterministic. In a scalar channel write $a_n,c_n$ for
the drift lengths before and after the thermostat, $\alpha_n$ for its
velocity multiplier, and $\sigma_n$ for the noise amplitude, with
$c_n\sigma_n\ne0$. Number the steps from zero. If $\theta$ denotes the
difference of the pre-thermostat launch positions, matching the first
position gives velocity gap $-\theta/c_0$. Each succeeding matched step
multiplies the gap by $-a_n/c_n$ as the common position forces cancel.
Consequently the reference readout of kick $j\ge1$ has the form
\eqref{eq:kick-model} with
\[
 b_j=-\frac{\alpha_j+a_j/c_j}{c_0\sigma_j}
            \prod_{i=1}^{j-1}(-a_i/c_i).
\]
This reduction uses no Gaussian assumption. The omitted first readout,
for kick zero, is an independent random variable with an almost everywhere
positive translated density. Adjoining it preserves equivalence and
singularity. The reference recursion is invertible by forward simulation.
Multiple coordinates can be listed as successive scalar rows.

Define
\[
 \psi_s(t)=\frac{t^2}{(s+|t|)^{2-\kappa}},\qquad
 \psi_s(0)=0,\qquad
 E_N(v)=\sum_{j=1}^N\psi_{s_j}(b_j^\top v),\qquad
 K=\{v:\sup_N E_N(v)<\infty\}.
\]

\begin{theorem}[Smoothing the kicks]\label{thm:kick-smoothing}
The set $K$ is a linear subspace. Record laws at $\theta$ and $\theta'$
are mutually absolutely continuous if $\theta-\theta'\in K$ and mutually
singular otherwise. A single Borel decoder recovers the orthogonal
projection of $\theta$ onto $K^\perp$ for all $\theta$ simultaneously on
one event of probability one in the noise variables.
\end{theorem}

\begin{corollary}[Two exponents]\label{cor:kick-power}
In one dimension suppose $|b_j|\asymp j^{-p}$ and $s_j\asymp j^{-q}$
for $p,q\ge0$. Exact recovery holds precisely when
\[
 p\le \min\left\{\frac{1}{\kappa},
                  \frac{1+(2-\kappa)q}{2}\right\}.
\]
For $s_j=0$ throughout the boundary is $p=1/\kappa$. Any fixed positive
smoothing restores the half-power boundary. All finite prefixes have
equivalent laws throughout these regimes.
\end{corollary}
\begin{proof}
For nonzero scalar $v$ the summands are comparable to
$j^{-2p+(2-\kappa)\min(p,q)}$. Divergence includes the harmonic case.
With zero smoothing the summands are $|b_j v|^\kappa$. Finite
equivalence follows from positivity almost everywhere.
\end{proof}

\subsection{A uniform estimate for translated densities}

Write $f_s$ for the density of $X+sG$ and
$H_s(t)=1-\int\sqrt{f_s(x)f_s(x-t)}\,dx$ for its squared Hellinger
distance from its translate. Constants below may depend on the fixed
density.

\begin{lemma}\label{lem:kick-hellinger}
Uniformly in $0\le s\le1$ and $t\in\mathbf R$,
\[
 H_s(t)\asymp\min\{\psi_s(t),1\}.
\]
In particular $H_s(t)\asymp_L\psi_s(t)$ on every $|t|\le L<\infty$.
\end{lemma}
\begin{proof}
For $s=0$ and $0<|t|<1/4$, the integral of the squared difference of
the two square roots over $|x|\le 2|t|$ is $O(|t|^\kappa)$ by the mass
bound there. Outside that interval Cauchy--Schwarz on the translation
segment bounds the integral by
\[
 t^2\int_{|x|\ge |t|}|(\sqrt f)'(x)|^2\,dx=O(|t|^\kappa).
\]
Indeed the squared derivative is $O(|x|^{\kappa-3})$ near zero on either
side and is integrable at infinity. Convolution contracts Hellinger
distance by Cauchy--Schwarz, so $H_s(t)\le C_1 |t|^\kappa$ for all $s$,
enlarging $C_1$ for larger translations.

This suffices for $s\le |t|$. For $0<|t|<s$ put $h=s+|t|$.
Given $X=x$, mark it with probability $\min(|x|/h,1)^2$.
Write $w$ for the marked subdensity and $u=f-w$. On marked
draws translate $X$ by $t$. On the remaining draws translate $G$
by $t/s$. Both operations translate $X+sG$ by $t$. Discarding
the mark and observing the sum contracts Hellinger distance. Hence
\[
 2H_s(t)\le \int(\sqrt{w(x+t)}-\sqrt{w(x)})^2\,dx
        +2(1-e^{-t^2/(8s^2)})\int u .
\]
Here $\int u=O(h^\kappa)$ and $\sqrt w$ vanishes continuously at
zero. On $0<|x|\le h$ its squared derivative is bounded by
$C h^{-2}|x|^{\kappa-1}$, using boundedness of a polynomial times
the Gaussian tail. Outside, use $C|x|^{\kappa-3}$. Thus
$\int|(\sqrt w)'|^2=O(h^{\kappa-2})$, and translation along the
segment bounds the first term by $O(t^2h^{\kappa-2})$. The second
has the same order since $h<2s$. This proves the upper estimate.

For the lower bound, write $\zeta=X+sG$ and
$w_0(z)=C\lambda_\pm^{(\kappa+1)/2}|z|^{\kappa-1}$ on the
respective half-lines. For every continuous compactly supported $F$,
\begin{equation}\label{eq:kick-tangent}
 h^{-\kappa}\mathop{\rm E} F(\zeta/h)
 \longrightarrow \int w_0(z)F(z)\,dz
 \qquad\text{as } (h,s/h)\to(0,0),\quad h>0 .
\end{equation}
Indeed, substitute $x=hz$ in the expectation. Integrate
$w_0(z)e^{-\lambda_\pm h^2z^2}F(z+(s/h)G)$ against Lebesgue measure
and the Gaussian law. For $s/h\le1$ this integrand is bounded
in absolute value by a constant times
$|z|^{\kappa-1}(1+G^2)/(1+z^2)$, using boundedness of
$(1+2x^2)F(x)$. This is integrable since $0<\kappa<2$.

One test suffices. Set $A(z)=(1-|z-2|)_+$, choose $b=2$ if
$\kappa\ne1$ and $b=-1$ otherwise, and put
\[
 D(z)=A(z)-|b|A(bz),\qquad B(z)=\int_{-3}^z D(v)\,dv .
\]
Since $\int D=0$, both $D$ and $B$ are supported in $[-3,3]$.
With $m=\int w_0 A>0$, a change of variables gives
\[
 c=\int w_0 B'=
 \begin{cases}
 m(1-2^{1-\kappa})&\kappa\ne1,\\
 m(1-\lambda_-/\lambda_+)&\kappa=1 .
 \end{cases}
\]
Thus $c\ne0$. The derivative $D$ is Lipschitz with constant $1+b^2$.
Taking $K(z)=(2+b^2)(5-|z|)_+$ gives, for $|u|\le1$,
\begin{equation}\label{eq:kick-envelope}
 |D(z)|\le K(z),\qquad
 |B(z+u)-B(z)-uD(z)|\le u^2 K(z).
\end{equation}

Set $P(x)=f_s(x)$ and $Q(x)=f_s(x-t)$. Factoring $P-Q$ and
applying Cauchy--Schwarz gives
\[
 \left|\int F(P-Q)\right|^2\le4H_s(t)\int F^2(P+Q).
\]
For $t\ne0$ take $h=M(s+|t|)$ with $M\ge1$ a sufficiently large
fixed constant, and set $\delta=t/h$, $Z=\zeta/h$.
For small $h$ and large $M$, \eqref{eq:kick-tangent} gives
$|\mathop{\rm E} D(Z)|\ge |c|h^\kappa/2$ and
$\mathop{\rm E}[K(Z)+K(Z)^2+B(Z)^2]\le C_0 h^\kappa$
with $C_0$ independent of $M$. Fix such an $M$ with
$C_0/M\le|c|/4$. By \eqref{eq:kick-envelope},
\[
 |\mathop{\rm E}[B(Z+\delta)-B(Z)]|\ge |c\delta|h^\kappa/4,
 \qquad
 \mathop{\rm E}B(Z+\delta)^2=O(h^\kappa).
\]
Using $F(x)=B(x/h)$ in the preceding inequality yields
$H_s(t)\ge c_1\delta^2h^\kappa=c_1 M^{\kappa-2}\psi_s(t)$.
When $h$ is bounded below, use $F(x)=x$ instead. The expectation
difference has magnitude $|t|$, and the second moments are uniformly
bounded for $s\le1$ and $|t|\le L$. Thus
$H_s(t)\ge c_L t^2\ge c_L^\prime\,\psi_s(t)$ there as well.
The case $t=0$ is immediate. For large $|t|$, the same test
gives $H_s(t)\ge c_2 t^2/(1+t^2)$ uniformly in $s$. Together
with $H_s(t)\le1$ this proves the global estimate.
\end{proof}

\subsection{Decoding one direction at a time}

\begin{proof}[Proof of Theorem~\ref{thm:kick-smoothing}]
For $a\ge1$ and a finite prefix,
\[
 a^\kappa E_N(v)\le E_N(av)\le a^2 E_N(v),\qquad
 E_N(v+w)\le 4(E_N(v)+E_N(w)).
\]
Indeed each cost increases with absolute displacement, and the
absolute sum is bounded by twice the larger magnitude. The scaling
bounds follow from the denominator in $\psi$. Thus $K$ is a subspace.

\paragraph{Equivalent shifts.}
For $\theta'-\theta\in K$ the Hellinger deficits are summable by
the upper bound in Lemma~\ref{lem:kick-hellinger}. This gives
equivalence by Kakutani's criterion \cite{Kak}. Here is a direct proof.
Write $P,Q$ for the two product laws, $R_I$ for the square root of
the likelihood of $Q$ relative to $P$ on a finite set of rows $I$,
and $H_j$ for their individual deficits. Independence gives
\[
 \int (R_I-R_J)^2\,dP
 =2\left[1-\prod_{j\in I\setminus J}(1-H_j)\right]
 \le 2\sum_{j\notin J} H_j,\qquad J\subseteq I .
\]
Enlarge $I$ to contain $J$ and the support of any cylinder event $A$.
Then $Q(A)\le2\int_A R_J^2\,dP+4\sum_{j\notin J} H_j$.
For fixed $J$ the inequality extends to the entire product sigma field
by the monotone class theorem. For $P(A)=0$ let $J$ exhaust the rows.
This proves $Q\ll P$, and interchanging the laws gives equivalence.

\paragraph{A scalar observation.}
Write $\zeta_j=X_j+s_jG_j$. Whenever
$\sum_j\psi_{s_j}(d_j)=\infty$ for deterministic signed $d_j$,
a single Borel rule recovers $t$ from $\zeta_j+d_j(t+e_j)$ on one
event for all $t$ and all $e_j\to0$. If $\sum d_j^2=\infty$, use
the weighted mean with numerator $\sum d_jY_j$ and denominator
$\sum d_j^2$ at deterministic horizons where the denominator
exceeds $k^2$. The noise variances are bounded, so Chebyshev and
Borel--Cantelli suffice. Otherwise $d_j\to0$. On $s_j\ge1/k$
the total cost is finite since it is bounded by
$k^{2-\kappa}\sum d_j^2$. For successive $k$ choose finite sets of indices, each beyond the preceding set, of nonzero coefficients with $s_j<1/k$
and cost at least one per block. Apply Lemma~\ref{lem:joint-robust}
to this subsequence. Its proof uses only the density and the
local estimate above.

\paragraph{The residual space.}
Call $W$ admissible if a Borel estimate $D(Y)$ leaves
$\theta-D(Y)\in W$ on one noise event of probability one for all
$\theta$. Choose an admissible subspace of least dimension. The
whole space is admissible. If $W\not\subseteq K$, restrict each row
to $W$ and write this functional as $d_j a_j$, with $d_j$ its norm
and $a_j$ of unit norm when $d_j>0$. Take $a_j=0$ otherwise.
Then $\sum_j\psi_{s_j}(d_j)=\infty$, since finite cost would imply
finite cost for every $v\in W$ by the scaling bound.

Some unit functional $a$ has infinite weight in every neighborhood
for the masses $\psi_{s_j}(d_j)$ at $a_j$. Otherwise a finite cover
of the unit sphere would give finite total weight. Choose finite sets, each beyond the preceding set,
of weight at least one with $\|a_j-a\|<1/k$ in block
$k$. On the resulting subsequence
\[
 Y_j-b_j^\top D(Y)=\zeta_j+d_j a_j(\theta-D(Y)).
\]
The scalar rule therefore reads $a(\theta-D(Y))$ on the common event.
The residual can depend on every noise coordinate. Pick $z\in W$
with $a(z)=1$ and add the decoded scalar times $z$ to $D(Y)$.
This leaves the residual in $\ker(a)\subsetneq W$, a contradiction.
Hence $W\subseteq K$. Projecting $D(Y)$ onto $K^\perp$ gives the
desired decoder and separates the laws for differences outside $K$.
The decoder uses no Hellinger lower bound. Even the row bound can
be dropped for this infinite-record theorem. Indeed for $|t|\ge1$
and $s\le1$ we have $\psi_s(t)\ge 2^{\kappa-2}|t|^\kappa$.
For differences in $K$ the displacements are therefore bounded,
as required by the upper estimate. The finite-sample argument below
retains the row bound.
\end{proof}

\paragraph{A second proof of the lower bound by repetition.}
A qualitative statement about infinite records gives a uniform
one-observation inequality. Write $e=\min\{\psi_s(t),1\}$.
If no positive lower constant worked, for each $n\ge1$ we could
choose a pair $(s_n,t_n)$ with $0<e_n$ and
$H_{s_n}(t_n)<2^{-n}e_n$. Repeat that row independently
$\lfloor 1/e_n\rfloor+1$ times. Each block has total capped cost
between one and two. The scalar decoder distinguishes launches
zero and one almost surely since the uncapped costs diverge.
Yet the sum of the deficits is finite, so the product laws are
equivalent. This contradiction proves the lower estimate. The
argument uses only the decoder and the summable-deficit implication,
both proved without the lower estimate.

\newpage
\subsection{Finite-sample accuracy}

The following procedure works for any finite number of rows, even
when they fail to span the parameter space. The error is measured
first in the design-dependent energy $E_N$, then in absolute distance
for a scalar parameter.

\paragraph{A finite test.}
Use bounded comparisons of square-root densities as in the testing
approach of Baraud, Birgé and Sart \cite[Sect.~6]{BBS}.
Let $p_j,q_j,r_j$ be the densities of observation $j$ under
candidates $x,y$ and truth $u$, respectively. Put
\[
 D=\tfrac12\sum_j\int(\sqrt{q_j}-\sqrt{p_j})^2,\qquad
 A=\tfrac12\sum_j\int(\sqrt{r_j}-\sqrt{p_j})^2 .
\]
Choose finite Borel versions of the densities. Set $0/0=0$ in the test. Write
\[
 T_{xy}=\frac1{32}\sum_j
 \frac{\sqrt{q_j(Y_j)}-\sqrt{p_j(Y_j)}}
      {\sqrt{q_j(Y_j)}+\sqrt{p_j(Y_j)}} .
\]
For $a,b,z\ge0$ and $v=(b-a)/(b+a)$, we have
\[
 e^{v/32}z^2\le z^2+\frac{b^2-a^2}{128}
                +\frac{(z-a)^2}{2}-\frac{(b-a)^2}{512}.
\]
Indeed $va^2\le(b^2-a^2)/4-(b-a)^2/4$.
Expanding $vz^2$ about $a$ and using $|va|\le|b-a|$ gives
\[
 vz^2\le (b^2-a^2)/4-(b-a)^2/8+9(z-a)^2.
\]
Now use $(vz)^2\le 2(b-a)^2+2(z-a)^2$ and
$e^w\le1+w+w^2$ for $|w|\le1$. Substitute the square roots of
$p_j,q_j,r_j$ for $a,b,z$, integrate and use independence to obtain
\[
 \Pr_u\{T_{xy}\ge0\}\le \mathop{\rm E}_u e^{T_{xy}}
 \le e^{A-D/256}.
\]
This bound allows the truth to differ from either candidate.

\paragraph{Finite nets.}
Fix $m>0$. In the closed radius-$m$ ball take a maximal net
$\mathcal N$ with $E_N(x-y)>1$ for distinct members. Compactness and
continuity ensure finiteness. Every point is within energy one of a
member. For each center $x$ in the ball and $R\ge1$, at most
$[3(128R)^{1/\kappa}]^d$ members $y$ have $E_N(x-y)\le R$.
Indeed, the translates by these $y$ of
\[
 S=\{z:\|z\|<m,\ E_N(z)<1/16\}
\]
are disjoint by the energy inequality of the preceding subsection.
Every point $w$ of such a translate satisfies $\|w-x\|<3m$ and
$E_N(w-x)<8R$. Thus the translates lie in
$x+3(128R)^{1/\kappa} S$ by scaling. Comparing volumes proves the
bound since $S$ is bounded and contains a neighborhood of zero.

\newpage
\paragraph{Exponential accuracy.}
For candidates and truth in the ball, Lemma~\ref{lem:kick-hellinger}
and the row bound give $D\ge 512c E_N(x-y)$ and
$A\le C E_N(x-u)$ with $c,C>0$ independent of the number of rows.
Minimize over $x\in\mathcal N$ the score
\[
 W_x=\sum_{y\in\mathcal N}\exp\{c E_N(x-y)+T_{xy}\}.
\]
With deterministic ties the minimizer $\widehat u$ is Borel.
Antisymmetry of $T$ gives
$\exp\{cE_N(x-\widehat u)\}\le\max(W_x,W_{\widehat u})=W_x$.
For a member $x$ with $E_N(x-u)\le1$,
\[
 \mathop{\rm E}_u W_x
 \le e^C\sum_{y\in\mathcal N}e^{-cE_N(x-y)}\le C_m .
\]
The last bound follows by summing over integer energy shells using
the volume estimate. Since
$E_N(\widehat u-u)\le4(E_N(x-\widehat u)+1)$, Markov's inequality gives
\begin{equation}\label{eq:kick-net}
 \Pr_u\{E_N(\widehat u-u)>4(R+1)\}\le C_m e^{-cR}.
\end{equation}

\paragraph{Finite precision of estimation.}
In the scalar model \eqref{eq:kick-model} with $K=\{0\}$,
define $\rho_N>0$ by $E_N(\rho_N)=1$ for sufficiently large $N$.
Continuity, strict growth above positive energy and divergence at
each fixed positive argument give existence, uniqueness and
$\rho_N\to0$. On every fixed interval $[-m,m]$, $m\ge1$, the
minimax expected absolute error is comparable to $\rho_N$.

Integrating \eqref{eq:kick-net} gives the upper bound since
$E_N(t\rho_N)\ge t^\kappa$ for $t\ge1$.
There is also a direct scalar proof. For $\rho_N\le1$
take the grid of multiples of $\rho_N$ from
$\lfloor-m/\rho_N\rfloor\rho_N$ through $\lfloor m/\rho_N\rfloor\rho_N$.
Minimize $\sum_y |x-y|e^{T_{xy}}$ over grid points $x$.
The distance of the minimizer to a grid point within $\rho_N$ of
truth is at most the score there, again by antisymmetry.
Its expectation is bounded by
$\rho_N\sum_{j\in\mathbf Z}|j|\exp(C-c|j|^\kappa)$,
using the density comparison on $[-m-1,m+1]$.

For the lower bound let $P,Q$ be the product laws at zero and
$\epsilon\rho_N$ with $\epsilon\in(0,1)$ fixed and small.
Their squared Hellinger distance is at most the sum of the marginal
deficits, bounded by $C\epsilon^\kappa$ by scaling.
For any event $F$, squaring $\sqrt{dQ}=\sqrt{dP}+(\sqrt{dQ}-\sqrt{dP})$
with respect to a common reference measure gives
$Q(F)\le2P(F)+4C\epsilon^\kappa$. Choose $\epsilon$ so the last
term is at most $1/4$. For any Borel estimator take $F$ to be the
event that it is at least $\epsilon\rho_N/2$.
Then either $P(F)$ or $Q(F^c)$ is at least $1/4$, giving risk at
least $\epsilon\rho_N/8$ at one of the two parameters.
For unsmoothed kicks $\rho_N=(\sum_{j\le N}|b_j|^\kappa)^{-1/\kappa}$.
At $|b_j|\asymp j^{-1/\kappa}$ the error therefore decreases only
as $(\log N)^{-1/\kappa}$.

\clearpage
\section{When rotation, kick regularity and recording precision interact}
\label{sec:joint}

The same timing exponent enters two tests with different endpoint
rules. A slowly decaying signal can still be recovered at the critical
power for the bath. At the critical power for recording precision, the
reported laws are already equivalent. We give both tests for a single
experiment and determine the intermediate case of overlapping laws.

\subsection{One experiment with three controls}

Use the planar split and notation of Section~\ref{sec:rotating}.
Freeze a schedule from Theorem~\ref{thm:persistence} for which
$E_n-p\log n$ has a finite limit. Its proof gives this condition
almost surely, including the two deterministic extremes. Write
\[
 p=\omega^2\frac{1+\rho\lambda}{1-\rho\lambda},\qquad
 u=B_0^{-1}(q_0+A_0w_0).
\]
Keep the fixed total drift, so $B_n^{-1}=(I+R_n)/h$, and take
$D_n=\alpha I$, $\Sigma_n=\sigma I$. Choose either
standard Gaussian kicks $\xi_n$ or independent components in fixed
laboratory coordinates with the law $X+s_nG$ of
Section~\ref{sec:kick-smoothing}. In the latter case use the same
density for both components. The turn signs of Appendix~B are now fixed.
Here $s_n\in[0,1]$ denotes the smoothing
scale, with $s_n\asymp n^{-q}$ for $n\ge1$,
$q\ge0$, or take $s_n=0$ throughout. In all cases the draws are
independent across steps. Define the limiting exponent
\[
 p_*=
 \begin{cases}
  1 & \text{Gaussian},\\
  \min\{2/\kappa,\ 1+(2-\kappa)q\} & \text{smoothed density},\\
  2/\kappa & \text{unsmoothed density}.
 \end{cases}
\]

Report $r_j$ from $q_j$ by either observation rule in
Section~\ref{sec:precision}, with bounded deterministic widths $m_j\ge0$.
The open cells $Q_j(r)$ use these widths, with a singleton at zero
width. Define
\[
 F_j(x)=(B_j^{-1}+R_jB_{j-1}^{-1})x+R_j(g_{j-1}+f_j)(x).
\]
Assume these maps are onto and uniformly bi-Lipschitz.
A sharp sufficient condition uniform over schedules is
\[
 \sup_{j\ge1}\operatorname{Lip}(g_{j-1}+f_j)<(3+\rho)/h .
\]
Indeed, after multiplication by $R_j^{-1}$ the linear part becomes
$(R_j^{-1}+2I+R_{j-1})/h$, taking $R_0=I$. Its eigenvalues lie in
$[(3+\rho)/h,(3+1/\rho)/h]$. Applying its inverse gives a contraction
for each target. The strict gap bounds the inverse Lipschitz constants
uniformly. For sharpness take $\omega=\pi/2$, so the first turn swaps
the axes. The direction contracted by $R_1$ is fixed by $R_2$.
Setting $g_1(x)+f_2(x)=-(3+\rho)x/h$ then makes $F_2$ vanish on
that entire line. The bound concerns invertibility of these maps.

Use the nonzero linear functional $\ell$ constructed in the proof of
Theorem~\ref{thm:rotating}, normalized there by $\ell(a)=1$.
Let
\[
 L_j=(-1)^j\ell P_j^{-1},\qquad
 H=\sum_{j\ge1}m_j j^{p/2},\qquad
 R_*=\sum_{j\ge1}\sup_r\operatorname{osc}_{Q_j(r)}(L_jF_j).
\]
The supremum is over allowed reports. Rescaling $\ell$ changes both
the scalar distance and the radius by the same factor.

\newpage
\begin{theorem}[Joint threshold]\label{thm:joint}
The exact position record recovers $\ell u$ precisely for $p\le p_*$.
For $p>p_*$ all launch laws are equivalent, even before reporting.
For $p\le p_*$ let $\Delta=|\ell(u-u')|$.
Then $R_*\asymp H$ and the reported laws are
\begin{itemize}
\item equivalent if $\Delta=0$ or $H=\infty$,
\item overlapping and incomparable if $0<\Delta<R_*<\infty$,
\item mutually singular if $\Delta>0$ and $\Delta\ge R_*$.
\end{itemize}
In particular, if $m_j\asymp j^{-s}$, $s\ge0$, sufficiently distant
launches in the observable coordinate can be separated without error
exactly when
\[
 \boxed{\qquad p\le p_*\quad\text{and}\quad p<2(s-1).\qquad}
\]
\end{theorem}

For example, take $\rho=1/2$, $\omega=1$, Gaussian kicks and
$s=4/3$. Both alternating turns ($p=1/3$) and independent fair turns
after the first ($p=1$) permit exact recovery from the full positions.
After rounding, only the alternating schedule still separates
sufficiently distant launches. The two experiments agree on every
drift eigenvalue, unsigned turn and mesh width.

With persistent turns $p=3$. Changing to $\kappa=1/2$ and $q=2$
gives $p_*=4$, so this schedule too reveals a coordinate from exact
positions. Its rounded laws are all equivalent at $s=5/2$.
A faster decrease in mesh width restores separation of distant launches.

\subsection{How to read a level in the presence of small errors}

The regime $p>1$ with a sufficiently irregular kick law needs an
extra argument. Weighted means can fail here. We first construct a
decoder stable under errors that may depend on the entire noise sequence.

\begin{lemma}\label{lem:joint-robust}
Let $d_n\ne0$ be deterministic, possibly signed, and suppose
$d_n,s_n\to0$ and $\sum_n\psi_{s_n}(d_n)=\infty$.
For independent errors $\zeta_n=X_n+s_nG_n$ of
Section~\ref{sec:kick-smoothing} there is a Borel rule which,
on one event of noise probability one, recovers $t$ from
\[
 y_n=\zeta_n+d_n(t+e_n)
\]
for every real $t$ and every sequence $e_n\to0$.
\end{lemma}

\begin{proof}
We widen the scale just enough to linearize all bounded shifts.
Put $r_n=|d_n|+s_n$, $v_n=\psi_{s_n}(d_n)$ and
\[
 L_n=\sqrt{1+\min\Big\{\sum_{j<n}v_j,\frac1{r_n}\Big\}},
 \qquad h_n=L_nr_n,\qquad a_n=d_n/h_n.
\]
Then $L_n\to\infty$ while $h_n^2\le r_n^2+r_n\to0$, so
$a_n,s_n/h_n\to0$. The weights
$w_n=a_n^2 h_n^\kappa=v_n L_n^{\kappa-2}$
satisfy
\[
 w_n\ge\frac{v_n}{1+\sum_{j<n}v_j}
 \ge\log\frac{1+\sum_{j\le n}v_j}{1+\sum_{j<n}v_j}.
\]
In particular $D_N=\sum_{n\le N}w_n\to\infty$.

Write $Z_n=\zeta_n/h_n$. By the scaling argument of
Lemma~\ref{lem:kick-hellinger}, for every continuous compactly
supported $F$,
\[
 h_n^{-\kappa}\mathbb E F(Z_n)\longrightarrow
 \int F(z)w_0(z)\,dz ,
\]
where $w_0$ is the unsmoothed two-sided power density there.
Use $B,K$ from \eqref{eq:kick-envelope}, so
$c=\int B'(z)w_0(z)\,dz\ne0$.

Consider the three sums
\[
 \sum_{n\le N}a_n[B(Z_n)-\mathbb E B(Z_n)],\qquad
 \sum_{n\le N}a_n^2 B'(Z_n),\qquad
 \sum_{n\le N}a_n^2 K(Z_n).
\]
Each has variance $O(D_N)$ by independence, the scaling limit
applied to the squared tests and $|a_n|\le1$. After division by
$D_N$ their expectations tend to $0,c,\int K w_0$,
respectively, by weighted averaging. Take deterministic horizons
$N_k$ with $D_{N_k}\ge k^2$. Chebyshev's inequality and
Borel--Cantelli give the three limits almost surely along these
horizons.

On this one event, fix any $t$ and any $e_n\to0$. Taylor's
formula with $u=a_n(t+e_n)$ gives
\[
 a_n[B(y_n/h_n)-B(Z_n)]
   = t a_n^2 B'(Z_n) + o(1)\,a_n^2 K(Z_n).
\]
Indeed the coefficient in absolute value is bounded eventually by
$|e_n|+|a_n|(t+e_n)^2$. Splitting off a finite prefix and using
the third limit shows that the summed remainder is $o(D_{N_k})$.
Thus the Borel rule
\[
 \lim_{k\to\infty}\frac{1}{cD_{N_k}}\sum_{n\le N_k}
 a_n\big[B(y_n/h_n)-\mathbb E B(Z_n)\big]
\]
returns $t$, assigning zero where the finite limit fails to exist.
\end{proof}

\subsection{Proof of the joint threshold}

\begin{proof}[Proof of Theorem~\ref{thm:joint}]
Write $z_n=P_na$ as in the rotating-axis proof. There
$\|z_n\|\asymp(n+1)^{-p/2}$, and $P_nv=z_n\ell(v)+O(e^{-\eta n}\|v\|)$.
Consequently the exact reference rows $(-1)^nT_n$ have exponentially
small action on $\ker\ell$, while
$\|T_nv\|\asymp_v n^{-p/2}$ for any fixed $v$ outside this kernel.
The Gaussian criterion gives the first test $p\le1$ for Gaussian
kicks. For the other kicks the sum of $\psi_{s_n}$ over the two
components of a vector is comparable to $\psi_{s_n}$ of its norm.
This follows from monotonicity and the scaling bounds in
Section~\ref{sec:kick-smoothing}. Apply Theorem~\ref{thm:kick-smoothing}
to the two rows per step, keeping the signs on the rows so the
noise law is unchanged. This gives precisely $p\le p_*$.
The first kick has a density positive almost everywhere and does
not affect these comparisons.

Suppose henceforth that $p\le p_*$. Put
\[
 \theta_n=B_n^{-1}q_n+R_nw_n,\qquad R_0=B_0^{-1}A_0.
\]
Then $\theta_0=u$ and elimination gives
\[
 \theta_j=F_j(q_j)-R_j\theta_{j-1},\qquad
 L_n\theta_n=\ell u+\sum_{j=1}^n L_jF_j(q_j).
\]
After any finite prefix, suffix laws with equal $L_n\theta_n$ are
equivalent. Indeed, the products after restart are $P_kP_n^{-1}$,
so the tail shift from a difference of restart levels with equal
projection decays exponentially. The first remaining position still
has a density positive almost everywhere. A measurable reference
kernel at any projected level is obtained by taking
$\theta_n=(-1)^nP_na$ times that level, $q_n=B_n\theta_n$
and $w_n=0$.

\paragraph{The inverse in the visible direction.}
The least singular value of $P_n$ decays exponentially. The relevant
inverse grows only polynomially. For $n\ge j\ge1$ we claim
\begin{equation}\label{eq:joint-inverse}
 \|L_j\|\asymp \|z_j\|^{-1},\qquad
 \|P_nP_j^{-1}\|\le C\|z_n\|/\|z_j\|.
\end{equation}
For $v\in\mathbb R^2$ set
$\phi_n(v)=\|P_nv\|/\|z_n\|$ and $\beta_n=\rho^n/\|z_n\|^2$.
The ratio $\beta_{n+1}/\beta_n$ tends to $\rho<1$, so
$\sum_{n\ge j}\beta_n\le C\beta_j$ uniformly in $j$, including the
finitely many initial indices. The exact height formula gives
$\|r_n(v)\|/\|z_n\|=\beta_n|\det(a,v)|\le \phi_n(v)$.
Apply $R_{n+1}$ to the decomposition
$P_nv=\ell_n(v)z_n+r_n(v)$.
Since $|\ell_n(v)|\le \phi_n(v)$, $\|R_{n+1}\|=1$ and
$\|z_{n+1}\|\ge\rho\|z_n\|$, we obtain
\[
 \phi_{n+1}(v)\le \phi_n(v)+\rho^{-1}\beta_n|\det(a,v)|.
\]
Summing gives $\phi_n(v)\le(1+C/\rho)\phi_j(v)$ for $n\ge j$.
This also bounds $|\ell(v)|$ by passage to the limit in the
slope inequality. Taking $v=P_j^{-1}x$ proves both upper bounds
in \eqref{eq:joint-inverse}. Finally $|L_jz_j|=1$ gives
the reverse bound.

\paragraph{Cells and overlap.}
A positive-width cell contributes an open interval $L_jF_j(Q_j(r))$,
since its image is open and connected. Its length is uniformly
comparable to $m_j\|L_j\|$, using balls about the center and the
two Lipschitz bounds. Hence $R_*\asymp H$. If the first $n$ widths include a positive one, then for almost every
report prefix the conditional law of the projected level has the
Lebesgue class on
\[
 \ell u+\sum_{j\le n}L_jF_j(Q_j(r_j)).
\]
This is the open-sum argument of Theorem~\ref{thm:precision}, with
each bi-Lipschitz image projected by a nonzero row. Projection preserves
the volume class on the projected open set by integration on sections.
Every finite position prefix has a positive density almost everywhere.
Thus a strict overlap for some cells gives a positive-measure overlap
of reports, by varying uniform-error centers slightly and keeping
grid centers fixed. The common suffix kernel then gives overlap for the
infinite records. Such a finite overlap exists whenever $\Delta<R_*$.

For $H=\infty$ use Theorem~\ref{thm:precision}'s middle-half argument.
A middle-half point permits shifts of at least $c m_j\|L_j\|$ in
both directions. Given past positions and reports, this event has
uniformly positive probability whenever $m_j>0$. For grids use a
fixed large box translated by the conditional location, offset far
enough from the coordinate axes in noise coordinates. On this box the
noise densities have a common positive lower bound. For the altered
kicks this follows by restricting $G$ to $[-1,1]$ in each component,
so the unsmoothed density is evaluated on compact intervals away from
zero. The box can contain complete cells occupying a fixed fraction
of its volume since the meshes are bounded. For uniform errors the
probability is $1/4$. Iterated conditioning thus makes the accumulated
two-sided radius infinite almost surely. Once it exceeds $\Delta$,
the realized projected level lies in the interior for both launches.
The common suffix kernel transfers null events in either direction
on the countable union over such prefix lengths.

\paragraph{Reading the correction when $H<\infty$.}
We show that the reports alone determine, almost surely, the scalar
\begin{equation}\label{eq:joint-scalar}
 t=\ell u+\sum_{j\ge1} L_j\big(F_j(q_j)-F_j(r_j)\big).
\end{equation}
The series has uniformly vanishing absolute tails. Run the reference
reconstruction on the reports and denote the resulting kicks by
$\widehat\xi_n(r)$. Write $V_j=F_j(q_j)-F_j(r_j)$.
For $n\ge1$, subtracting the true update gives
\[
 \widehat\xi_n(r)=\xi_n+
 (-1)^nT_n\left[u+\sum_{j=1}^{n-1}(-1)^jP_j^{-1} V_j\right]
 +O(m_n+m_{n+1}).
\]
Indeed $w_n=B_{n-1}^{-1}q_n+(g_{n-1}+f_n)(q_n)-\theta_{n-1}$.
Use this identity in
$\Sigma_n\xi_n=B_n^{-1}(q_{n+1}-q_n)-(D_n+R_n)w_n$
and expand both $\theta_{n-1}$ terms. Write $W_j(x)=B_{j-1}^{-1}x+g_{j-1}(x)+f_j(x)$.
Then $R_jW_j=F_j-B_j^{-1}$, so $W_j$ has a uniform Lipschitz
constant, as $\|R_j^{-1}\|\le1/\rho$ and
$\|B_j^{-1}\|\le2/h$. The local part of the $j$th kick is
$\sigma^{-1}(B_j^{-1}y-F_j(x)-\alpha W_j(x))$ at successive
positions $x,y$. Thus its change is bounded by
$C(m_j+m_{j+1})$. After division by the signed pivot defined below,
the local errors are absolutely summable since
$\|z_{j+1}\|\le\|z_j\|\le\|z_{j-1}\|$.

Take a component $i_n$ of maximal magnitude in $T_na$, resolving ties
deterministically, and put $d_n=|(T_na)_{i_n}|\asymp n^{-p/2}$,
$\eta_n=\operatorname{sgn}((-1)^n(T_na)_{i_n})$. Then
\[
 (\widehat\xi_n(r))_{i_n}=(\xi_n)_{i_n}+\eta_n d_n(t+o(1)).
\]
For each fixed vector $v$, the ratio $(T_nv)_{i_n}/(T_na)_{i_n}$
tends to $\ell(v)$ by the rank-one approximation. By
\eqref{eq:joint-inverse} the $j$th contribution to the normalized sum
is bounded by $C m_j/\|z_j\|$, a summable sequence. Dominated
convergence gives the asserted limit, since the local remainder
divided by $d_n$ also tends to zero.

If $p\le1$, sum these observations with weights $\eta_n d_n$ and
divide by $\sum d_n^2$. The unbiased noise part has variance at most
a constant divided by that divergent sum. Use the subsequence
argument of Section~\ref{sec:precision}. The weighted averages of the
vanishing errors tend to zero. For $1<p\le p_*$ we necessarily have
the altered kick law with $s_n\to0$ and
$\sum_n\psi_{s_n}(d_n)=\infty$. Apply Lemma~\ref{lem:joint-robust} with the signed coefficients
$\eta_n d_n$ to recover $t$. This step allows the residuals and the target to depend on the noise.

As in Theorem~\ref{thm:precision}, positive prefix densities and
uniform tails give $t-\ell u$ a common compact support. Its translates
exclude domination either way for $\Delta>0$. The first positive-width
open interval, if present, absorbs the tail. Thus $t$ eventually lies in
\[
 \ell u+\sum_{j\le n}\big(L_jF_j(Q_j(r_j))-L_jF_j(r_j)\big).
\]
Countable dense subsets give measurable endpoints. Openness forces
$\Delta<R_*$ for shared reports, proving singularity at and above
a positive radius. Zero widths throughout give exact recovery. Equal
levels preserve equivalence through the common channel. The series
test yields the stated powers.
\end{proof}

\end{document}